\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage{amssymb,booktabs}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.85in,centering]{geometry}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Cyclic lifts and sharp quadratic tests for tensor restrictions},
 pdfauthor={Kevin Cui},pdfsubject={Tensor restrictions and induced matchings}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\oo}{\mathbf 1}
\newcommand{\RS}{\mathrm{RS}}
\newcommand{\Cyc}{\mathcal C}

\newcommand{\eqn}[1]{\eqref{eq:#1}}
\newcommand{\Lean}[1]{\texttt{\small #1}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\textup{doi:#1}}}
\title[Cyclic lifts and quadratic tests]{Cyclic lifts and sharp quadratic tests for tensor restrictions}
\author[Kevin Cui]{Kevin Cui}
\date{December 29, 2026}
\thanks{Kevin Cui, ORCID \href{https://orcid.org/0009-0000-7935-6525}{0009-0000-7935-6525}.
A verification statement and an AI use declaration appear at the end.}
\subjclass[2020]{Primary 15A69, 05C35, Secondary 15A15, 26D15, 68Q17}
\keywords{Subrank, interpolation, cyclic groups, induced matchings, Brascamp--Lieb inequalities}
\begin{document}
\begin{abstract}
Signed scalar interpolation on $J$ copies of a tensor can be
replaced, up to a constant factor in the number of output labels,
by a single congruence modulo $J$. This holds for fixed order
when the exponent is a sum of integer weights assigned to the
output rows. A cycle of width $J$ realizes the congruence and
replicates each retained label $J$ times. For coordinate rows
at all but one site and support determined by those coordinates
we obtain an induced matching. We use this conversion to bound
interpolation by triangle packing and to compare it with
coordinate selection at different word lengths. For a family
of weighted graph tensors we construct coordinate restrictions
with a loss of order $\sqrt n$ bits relative to the sum of the
individual cut bounds. At four sites the sharp coefficient is
$\sqrt{(3/2)\log_2(16/7)}$ for a class of quadratic tests
under an alphabet volume bound and a substitution condition. The proof combines a
sharp Brascamp--Lieb inequality for integral projections with a
dimension-uniform count of quadratic values.
\end{abstract}
\maketitle

\section{Introduction}

Let $d\ge1$, let $L$ be a finite set of labels and let
$A:L^d\times L\to\QQ$ be an array. We distinguish the last
position and write $(\sigma,l)$ for an index, with
$\sigma=(\sigma_1,\ldots,\sigma_d)$. Let $\bar l=(l,\ldots,l)$.
Choose $d$ functions $w_i:L\to\ZZ$ and put
\[
             W(\sigma)=\sum_{i=1}^d w_i(\sigma_i).
\]
For each $l$ let
\begin{equation}\label{eq:exponential}
         F_l(t)=\sum_{j=1}^J c_{lj} z_{lj}^{\,t},\qquad
       c_{lj}\in\QQ,\quad z_{lj}\in\QQ\setminus\{0\},\quad J\ge1.
\end{equation}
Our hypothesis is
\begin{equation}\label{eq:filter}
          A(\sigma,l)F_l(W(\sigma))\ne0
                  \quad\Longleftrightarrow\quad \sigma=\bar l.
\end{equation}
Thus the filtered array is diagonal with nonzero diagonal entries.
A rescaling in the last position sets every such entry to one.
We call $J$ the number of terms. Zero coefficients are allowed.

For a cyclic group $\ZZ/q$ and functions $b_i:L\to\ZZ/q$ write
$B(\sigma)=\sum_i b_i(\sigma_i)$. On a subset $S\subseteq L$ the
corresponding congruence condition is
\begin{equation}\label{eq:mod}
  A(\sigma,l)\ne0\ \text{ and }\ B(\sigma)=B(\bar l)
        \quad\Longleftrightarrow\quad \sigma=\bar l
         \qquad(\sigma\in S^d,\ l\in S).
\end{equation}

\newpage
\begin{theorem}\label{th:main}
Set $s=\lceil J/d\rceil$ and $C_d=2(8d^2+2)^d$.
\begin{enumerate}
\item If \eqn{filter} holds, there is $S\subseteq L$ of size
at least $|L|/C_d$ on which \eqn{mod} holds for $q=J$.
The residues $b_i$ on $S$ can be taken in $[0,s-1]$.
The same representatives serve as new integer weights in
\eqn{filter}, with positive nodes $2^j$ for $0\le j\le d(s-1)$,
independent of $l$. This uses at most $J$ terms.
\item Conversely, if \eqn{mod} holds for $q=J$ on $L$,
a subset of size at least $|L|/d^d$ admits \eqn{filter}
with these nodes and weights in $[0,s-1]$.
\end{enumerate}
\end{theorem}

Both statements are uniform in the magnitude of the weights and
the bit sizes of the rational coefficients. They apply to a fixed
array $A$, with no changes to its entries. The number of variables
in $W$ matters. With a single variable each column has its own row filter. With two variables, \eqn{filter} is relevant to
restrictions of matrix multiplication.

\subsection*{Context}
The conversion of a degeneration into a restriction by polynomial
interpolation is standard. See Christandl, Jensen and Zuiddam
\cite{CJZ} and Christandl, Gesmundo, Lysikov and Steffan
\cite[Section~4]{CGLS}. In our direction of conversion the
starting data are an exact diagonal identity and the common
integer weights. Neither positivity of $W$ nor a degree bound on
a degeneration is assumed. The scalar condition is substantial.
In general the maps on different summands of a direct sum can
be chosen independently.

Alman and B{\l}asiok \cite[Section~3.6]{AB} identify the largest
coordinate diagonal in a matrix multiplication tensor with a
tripartite version of the Ruzsa--Szemer\'edi problem. Our
three-site application reduces signed scalar interpolation to that
same extremal problem on a larger vertex set. The growth of this
set is linear in $J$ and is accompanied by a linear increase in
the number of triangles. This second factor is needed when
comparing with the cut bound for $J$ copies.

\subsection*{Applications}
We first convert the congruence into a cyclic extension of a
tensor. In the coordinate setting the resulting induced matching
is a union of translation orbits. These orbits are also
sufficient to recover an interpolation at the same cost
(Theorem~\ref{th:coordinate}). The applications to graph tensors
use both directions of this comparison.

Sections~\ref{sec:family}--\ref{sec:transfer} concern words in
leaf pairs of a binary tree. Changing the length by a bounded
factor allows one to pay for the cyclic extension with a
polynomial loss in the number of labels relative to the sum of
the cut bounds. The main difficulty is to preserve the supply of
words, since many different words may encode the same tensor.
In Section~\ref{sec:construct} we use the cycles to test whether
a sum of local quadratic forms vanishes. The number of available
labels is controlled by six projected volumes in the four-site
case. This leads to a determinant inequality
(Theorem~\ref{th:weighted}) and the sharp integral bound
(Corollary~\ref{cor:BL}). We also give a lattice version
\eqn{thick} and an example showing why it needs a volume
hypothesis.

The last step in this comparison is quantitative.
For four sites, under a volume condition and a test on
substitutions of a single edge, the loss is
\[
        \sqrt{\tfrac32\log_2(16/7)n}+O(\log n)
               \quad\text{bits}.
\]
Theorem~\ref{th:sharp} gives the same coefficient for purely
cyclic, purely scalar and combined tests. Its proof uses the
integral inequality for the cost of projection and a packing
argument for the cost of distinguishing different symbols.
Section~\ref{sec:scope} identifies the results verified in Lean,
including the exact maximum in the determinant calculation.

\section{Counting zeros and selecting residues}\label{sec:round}

\subsection{An integer zero count}
The nodes in \eqn{exponential} may have either sign and may
coincide. Fixing the parity of the exponent takes care of signs.

\begin{lemma}\label{lem:zeros}
Let $F$ have the form \eqn{exponential}. If $F(t)\ne0$, then
\[
        \big|\{r\in\ZZ:F(t+2r)=0\}\big|\le J-1.
\]
\end{lemma}
\begin{proof}
The function $f(r)=F(t+2r)$ is a sum of $J$ exponentials with
positive bases $z_j^2$. For $a>0$ put
$\Delta_a f(r)=f(r+1)-a f(r)$. Each step with a base of the sum
kills the corresponding term.

For a function on the integers call $k$ increasing arguments
weakly alternating if, for some $\epsilon=\pm1$, its values
multiplied successively by $\epsilon,-\epsilon,\epsilon,\ldots$
are nonnegative. If $f$ has $k\ge2$ such arguments, then
$\Delta_a f$ has at least $k-1$. Indeed, between $x<y$ with
$\epsilon f(x)\ge0$ and $\epsilon f(y)\le0$ there is
$x\le i<y$ with $\epsilon\Delta_a f(i)\le0$. Otherwise the
recurrence gives $\epsilon f(y)>0$. The half-open intervals
between successive arguments are disjoint.

A nonzero function annihilated by $J$ such steps has at most
$J$ weakly alternating arguments. This follows by induction,
since if the first difference is zero everywhere the function
is a nonzero geometric progression of constant sign. If there
were $J$ different zeros, adjoining any earlier integer and
choosing the initial sign there would give $J+1$ weakly
alternating arguments. Here $f(0)\ne0$, proving the lemma.
\end{proof}

\subsection{Simultaneous avoidance}
We now compress all the weights into one cyclic group. The same
maps will be used for every retained value of the last index.

\begin{lemma}\label{lem:code}
Assume \(F_l(W(\bar l))\ne0\) for all $l$. Set
$Q=8dJ+2$. There are $S\subseteq L$, $|S|\ge |L|/2$, and
$b_i:L\to\ZZ/Q$ such that
\begin{equation}\label{eq:code}
   B(\sigma)=B(\bar l)\quad\Longrightarrow\quad
                     F_l(W(\sigma))\ne0
                \qquad(l\in S,\ \sigma\in L^d).
\end{equation}
\end{lemma}

\begin{proof}
Put $a=4dJ$, $q=a+1$, so $Q=2q$ and $q$ is odd. For $l\in L$
let
\[
      E_l=\{2r:r\in\ZZ,\ F_l(W(\bar l)+2r)=0\}.
\]
Each $E_l$ has fewer than $J$ elements and omits zero.
Choose a prime $p>a^2$ larger than every absolute value appearing
in these sets. Put $h=\lfloor p/a\rfloor$. Then
$ah\le p<qh$, since $h\ge a$. Choose $\alpha$ uniformly in
$\ZZ/p$. Call $l$ good if for every $e\in E_l$ the residue
$\alpha e$ lies outside the reduction modulo $p$ of
\[
                         [-dh+1,dh-1]\cap\ZZ .
\]
Each $\alpha e$ is uniform. The probability of failure is at
most $J(2dh-1)/p\le1/2$. Fix $\alpha$ making at least half of
the labels good and take $S$ to be the good labels.

Write $r(x)$ for the least nonnegative representative of
$\alpha x\bmod p$. Define
\[
     u(x)=\lfloor qr(x)/p\rfloor,\qquad
     b_i(l)=q w_i(l)+2u(w_i(l))\pmod {2q}.
\]
For $x_i=w_i(\sigma_i)$ and $y_i=w_i(l)$, let $D$ denote
summation at $x_i$ minus summation at $y_i$. For example,
$D u=\sum_i(u(x_i)-u(y_i))$. If $B(\sigma)=B(\bar l)$, then
\[
     W(\sigma)-W(\bar l)\in2\ZZ,\qquad D u=qk\quad(k\in\ZZ).
\]
The first assertion follows modulo $2$, the second modulo $q$.
Since $0\le qr(x)-pu(x)<p$,
\[
             |q(D r-pk)|<dp<dqh.
\]
Consequently $\alpha(W(\sigma)-W(\bar l))$ is represented
modulo $p$ by an integer of absolute value less than $dh$.
For a good $l$ the even difference cannot belong to $E_l$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Apply Lemma~\ref{lem:code}. In $[0,Q-1]$ partition the possible
representatives of $b_i(l)$ into consecutive intervals of size $s$
with the last one possibly shorter. There are at most $8d^2+2$
intervals, since $J\le ds$. Fix one interval per position,
retaining the largest class of labels in $S$. Subtract each
interval's left endpoint from the corresponding representatives,
giving integers $a_i(l)$ in $[0,s-1]$. On this class an equality
between sums of the new weights implies equality modulo $Q$ for
the old weights. Each new sum belongs to $[0,d(s-1)]$, which is
contained in $[0,J-1]$. Equality of the new sums modulo $J$ is
therefore ordinary equality.

For each remaining $l$ set $t_l=\sum_i a_i(l)$. Use the polynomial
\begin{equation}\label{eq:nodes}
             P_l(X)=
        \prod_{\substack{0\le u\le d(s-1)\\u\ne t_l}}(X-2^u).
\end{equation}
The value $P_l(2^t)$ is nonzero among the possible sums exactly
at $t=t_l$. Expanding the product gives a filter of the required
form. This proves (1). For (2) start with the original
representatives in $[0,J-1]$. The same partition has at most $d$
intervals, so at least $|L|/d^d$ labels remain. Repeat
\eqn{nodes}.
\end{proof}

\subsection{Deleting the filter altogether}
A further loss depending on $J$ yields a diagonal in the original
basis.

\begin{proposition}\label{prop:delete}
Under \eqn{filter} some subset of at least
$|L|/(2(8dJ+2)^d)$ labels restricts $A$ itself to a diagonal with
nonzero diagonal entries. For each fixed $d$ the exponent of $J$
is best possible for general arrays.
\end{proposition}
\begin{proof}
Take a largest class in $S$ on which the $d$ values $b_i(l)$ of
Lemma~\ref{lem:code} are fixed. Every mixture within this class
satisfies the congruence there.

For sharpness let $n\ge1$, $L=\{0,\ldots,n\}^d$ and
$w_i(l)=l_i$. Define a zero-one array by
\[
 A(\sigma,l)=1
    \quad\Longleftrightarrow\quad
    \sigma=\bar l\ \text{ or }\ W(\sigma)\ne W(\bar l).
\]
The polynomial construction with sums from $0$ to $dn$ recovers
the diagonal with $J=dn+1$ terms. But if $l\ne t$, choose
$i$ with $l_i\ne t_i$. Replacing just the $i$th entry of
$\bar l$ by $t$ leaves a nonzero entry of $A$ in the column $l$.
Thus no two common labels work before filtering.

For $d\ge2$ even independent coordinate selections at the sites
cannot keep two entries on a diagonal. Suppose the two selected
entries are $(u,l)$ and $(v,t)$, where $u,v\in L^d$ differ at
every position and $l\ne t$. In column $l$ the entries at $v$ and
at $v$ with any one position changed to the corresponding
position of $u$ must vanish. Thus
\[
                w_i(v_i)=w_i(u_i)\quad(1\le i\le d).
\]
We get $W(u)=W(v)=W(\bar l)$, so the nonzero entry in column $l$
requires $u=\bar l$. The symmetric argument gives $v=\bar t$.
The displayed equalities now give $l=t$, a contradiction.
\end{proof}

The example concerns coordinate selection in general arrays.
It does not show optimality of this loss for graph tensors or for
arbitrary linear maps.

\section{Cyclic lifts}\label{sec:cycle}

For a tensor $T$ over $\QQ$ write $Q(T)$ for its exact subrank,
the largest size of a unit diagonal obtained by applying a
linear map at each position. Let $Q_{\rm mon}(T)$ denote the
corresponding maximum using coordinate selections and rescaling
in a specified basis. The product $T\boxtimes U$ pairs
corresponding tensor factors. The cycle tensor $\Cyc_{d+1}(q)$
has one variable $x_i\in\ZZ/q$ on each edge, indexed from $0$
through $d$. Its basis terms, each of coefficient one, are
\[
           (x_0,x_1),\ (x_1,x_2),\ldots,
                       (x_{d-1},x_d),\ (x_d,x_0).
\]
The definition allows two parallel edges when $d=1$.

\subsection{The lifted array}
Given $b_i:L\to\ZZ/q$, for a label $l$ and a start $u\in\ZZ/q$
set
\[
         P_0(l,u)=u,\qquad P_i(l,u)=u+\sum_{j=1}^i b_j(l).
\]
In $A\boxtimes\Cyc_{d+1}(q)$ choose at each position the
coordinates indexed by $(l,u)$ with $l\in S$, $u\in\ZZ/q$.
At position $i\le d$ the chosen coordinate is
\[
               \bigl(l,P_{i-1}(l,u),P_i(l,u)\bigr),
\]
and at the last it is $(l,P_d(l,u),P_0(l,u))$.
This choice keeps the entire orbit of every label under
simultaneous translation of the edge variables.

\begin{lemma}\label{lem:orbit}
The lifted array on $S\times\ZZ/q$ is diagonal with nonzero
diagonal entries if and only if \eqn{mod} holds.
\end{lemma}
\begin{proof}
Fix the last label $(l,u)$ and the first $d$ old labels $\sigma_i$.
A consistent path must start at $u$ and have successive increments
$b_i(\sigma_i)$. Its required endpoint is $u+B(\bar l)$.
Thus a choice of starts for all other rows exists exactly when
$B(\sigma)=B(\bar l)$. If so the starts are unique, and the entry
equals $A(\sigma,l)$. When $\sigma=\bar l$ every start equals $u$.
\end{proof}

\subsection{Fixed rows with scalar weights}
Suppose $A$ is obtained from $T$ by arbitrary fixed local maps.
In copy $j$ of $T$ multiply output row $l$ at site $i\le d$ by
$z_j^{w_i(l)}$ and at the last site by $c_{lj}$. Summing the
outputs over copies gives \eqn{filter} when the result is a
diagonal with nonzero diagonal entries. Here the $z_j$ are
independent of $l$. The fixed maps may have arbitrary signs and
may cancel contributions of different basis terms.

\begin{corollary}\label{cor:fixed}
If this construction extracts $R$ labels from $J$ copies of $T$,
then
\[
  Q(T)\ge\frac{R}{2(8dJ+2)^d},\qquad
  Q\bigl(T\boxtimes\Cyc_{d+1}(J)\bigr)
               \ge \frac{JR}{C_d}.
\]
Replacing $J$ by $8dJ+2$ in the cycle width gives the lower bound
$(8dJ+2)R/2$.
\end{corollary}
\begin{proof}
Use Proposition~\ref{prop:delete} for the first assertion. For the
second, apply the fixed maps to $T$, then use
Theorem~\ref{th:main}(1) and Lemma~\ref{lem:orbit}. The last
assertion follows directly from Lemma~\ref{lem:code}.
\end{proof}

In particular for a square matrix multiplication tensor of
size $a$, the cycle product in the corollary is the matrix
multiplication tensor of size $aJ$. Its three edge indices are
pairs of indices. The theorem permits arbitrary fixed matrices
on the three factors, with the indicated row scalings in the
different copies. It imposes no restriction on the input entries
of $T$.

\section{Coordinate rows and arbitrary final maps}\label{sec:coordinate}

Let
\begin{equation}\label{eq:source}
 T=\sum_{x\in X}a_x\,
   e_{r_1(x)}\otimes\cdots\otimes e_{r_d(x)}\otimes e_{s(x)},
               \qquad a_x\ne0.
\end{equation}
Here $X$ is finite. Suppose $(r_1,\ldots,r_d)$ is injective.
Graph tensors with all vertices retained have this property
because every edge has at least one endpoint among the first
$d$ vertices. In particular the condition allows parallel edges.

At site $i\le d$ choose an input coordinate $u_i(l)$ for
output row $l$. On copy $j$ use $z_j^{w_i(l)}$ times that
coordinate functional, with $z_j\in\QQ\setminus\{0\}$.
Coordinates may be reused. Allow an arbitrary last matrix
$V_j$ in each copy. Write $P(T,J)$ for the largest diagonal
size obtainable with $J$ copies in this way. Zero last matrices
can pad a shorter list.

A collection of basis terms is an \emph{induced matching} if
it uses different coordinates at each site and the only
support terms on the selected coordinates are the chosen terms.
For $T\boxtimes\Cyc_{d+1}(q)$ consider induced matchings that
are unions of full orbits under simultaneous translation of the
cycle variables. Write $O(T,q)$ for the largest number of orbits
in such a matching. Each orbit has $q$ members.

\begin{samepage}
\begin{theorem}\label{th:coordinate}
For every $J\ge1$,
\begin{equation}\label{eq:equal}
          \frac{O(T,J)}{d^d}\ \le\ P(T,J)\
                \le\ C_d O(T,J).
\end{equation}
Furthermore, for $Q_0=8dJ+2$,
\[
    P(T,J)\le 2O(T,Q_0),\qquad
    O(T,J)\le P(T,d(J-1)+1).
\]
In the first conversion in \eqn{equal} one can use the nodes
$1,2,4,\ldots$.
\end{theorem}
\end{samepage}

\begin{proof}
Let $L$ index a diagonal obtained by the given operations. For
each $l$ there must exist $g_l\in X$ such that
$r_i(g_l)=u_i(l)$ for every $i$. This term is unique. A mixture
$(\sigma,l)$ is called compatible with the chosen coordinates when
some $x\in X$ satisfies
\begin{equation}\label{eq:mix}
            r_i(x)=r_i(g_{\sigma_i})\quad(1\le i\le d),
               \qquad s(x)=s(g_l).
\end{equation}

For such a mixture the output entry is
\[
             a_x\sum_{j=1}^J V_j(l,s(g_l))z_j^{W(\sigma)}.
\]
It is nonzero exactly at $\sigma=\bar l$. Thus \eqn{filter}
holds with $A$ the indicator of compatibility. Off this indicator
we need no condition on the exponential sum. This is why the last
matrix can vary freely.

For any assignment $b_i$ of residues, choose the terms with
old support $g_l$ and cycle variables $P_i(l,u)$.
They form an induced matching, with one orbit per label, exactly
when \eqn{mod} holds for this $A$. Indeed the path argument of
Lemma~\ref{lem:orbit} applies to each compatible mixture. An
all-equal set of labels then gives the unique old term $g_l$
and the unique translated path. Two distinct selected labels
cannot use the same coordinate at one position, since exchanging
that position alone would give a mixed selection on the support.
This proves both upper bounds on $P(T,J)$.

Conversely choose one representative of every orbit with start
zero. Its old term is $g_l$ and its successive differences are
$b_i(l)$. The matching property implies \eqn{mod}. Use
Theorem~\ref{th:main}(2) to keep at least $1/d^d$ of these labels.
Choose the old coordinates at the first $d$ sites and let last
row $l$ be supported only at $s(g_l)$, with entries taken from
the coefficients of \eqn{nodes}. Rescale to absorb $a_{g_l}$
and the nonzero value at the desired sum. This proves the lower
bound. Keeping the original representatives in $[0,J-1]$
and interpolating on $[0,d(J-1)]$ uses $d(J-1)+1$ terms and
keeps all the orbits.
\end{proof}

For a single basis term, $O(T,J)$ is the largest size of a
$(d+1)$-colored zero-sum matching in $\ZZ/J$. Indeed take the
first $d$ colors to be $b_i(l)$ and the last to be $-B(\bar l)$.
Condition \eqn{mod} is precisely that a zero sum requires all
the labels to agree. The orbit condition in
Theorem~\ref{th:coordinate} specifies which matchings the reverse
construction handles. A general induced matching need not be a
union of full orbits.

\subsection*{A small example}
For $d=2$, $T=1$ and $J=3$ take labels $0,1$ and weights
$w_i(l)=l$. Use nodes $1,2,4$ and last rows $(8,-6,1)$ and
$(2,-3,1)$. They evaluate $(X-2)(X-4)$ and $(X-1)(X-2)$
at $X=2^{\sigma_1+\sigma_2}$. The diagonal entries are $3,6$.
The corresponding lift over $\ZZ/3$ uses the triples
$(t,t+l,t+2l)$ for $t\in\ZZ/3$ and $l\in\{0,1\}$. Its six
triangles are edge-disjoint, and the only equality
$i+j=2l\bmod 3$ among the two labels has $i=j=l$.

\section{Tripartite graphs}\label{sec:triangle}

Write $\RS(M)$ for the largest number of triangles in a tripartite
graph with at most $M$ vertices in each part and with all its
triangles edge-disjoint. Set $\rho(M)=\RS(M)/M^2$.
The triangle removal lemma implies $\rho(M)\to0$. We will use
the quantitative form
\begin{equation}\label{eq:rs}
                     \rho(M)\le O(2^{-c\log^* M})
\end{equation}
for an absolute $c>0$. Here $\log^*$ counts iterated base-two
logarithms down to $1$. See \cite[Theorem~26]{AB} and \cite{Fox}.

For each $l\in L$ take a triple $(x_l,y_l,z_l)$ from three parts
of size at most $M$. The triples need not be distinct. Suppose
$\alpha_l,\beta_l$ are integers and $F_l$ are as in
\eqn{exponential}. Require
\begin{align}
 F_l(\alpha_l+\beta_l)&\ne0,\label{eq:live}\\
 y_i=y_j,\quad z_j=z_l,\quad x_l=x_i,\quad
 F_l(\alpha_i+\beta_j)&\ne0
        \quad\Longrightarrow\quad i=j=l.\label{eq:kill}
\end{align}

\begin{theorem}\label{th:tri}
Under \eqn{live}--\eqn{kill}, with $Q_0=16J+2$,
\[
          |L|\le \frac{2\RS(MQ_0)}{Q_0}
                \le 36JM^2\rho(MQ_0).
\]
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:code} with two weights $\alpha_i,\beta_j$.
It gives residues $a_i,b_i$ and at least $|L|/2$ retained labels.
For every retained $l$ and $t\in\ZZ/Q_0$ insert the triangle
\[
       (x_l,t),\qquad(y_l,t+a_l),\qquad(z_l,t+a_l+b_l).
\]
Take any triangle in the resulting graph. Suppose its three edges
come respectively from translates of $i,j,l$ in this cyclic order.
Agreement at the three vertices gives the three old equalities
in \eqn{kill} and $a_i+b_j=a_l+b_l$. By \eqn{code} and
\eqn{kill}, $i=j=l$. All three starts then coincide.
In particular no edge can come from two different choices, by
replacing that one edge in an inserted triangle. Thus there are
at least $Q_0|L|/2$ edge-disjoint triangles and no other triangles.
The last inequality uses $Q_0\le18J$.
\end{proof}

\subsection{Grouping a graph tensor}
Let each edge of a graph carry a finite alphabet. The tensor is
the sum over assignments of one symbol to every edge, with each
vertex receiving its incident symbols in a fixed order. Partition
the vertices into three nonempty sets $A,B,C$, placing the
distinguished site in $C$. Merge the symbols on the three groups
of crossing edges $CA,AB,BC$ into alphabets of sizes at most $M$.

\begin{corollary}\label{cor:graph}
For such a graph tensor the number $P(T,J)$ satisfies the bound
of Theorem~\ref{th:tri}, for every choice of the three sets.
In particular $P(T,J)/(JM^2)\to0$ whenever $MJ\to\infty$.
\end{corollary}
\begin{proof}
Take the witnesses $g_l$ from Theorem~\ref{th:coordinate}. Let
$(x_l,y_l,z_l)$ be their symbols on $CA,AB,BC$, respectively.
Sum the first-site weights in $A$ to obtain $\alpha_l$ and those
in $B$ to obtain $\beta_l$. Absorb the weights in $C$ into the
coefficients of $F_l$, using the last row at $s(g_l)$.

The three equalities of crossing symbols in \eqn{kill} permit
using the internal symbols of $g_i,g_j,g_l$ inside $A,B,C$
respectively. The resulting assignment satisfies \eqn{mix} with
each of the three sets using its own label. Since the first
addresses determine all edge symbols, no other assignment
contributes to that output. This proves \eqn{live} and
\eqn{kill}. Apply the theorem.
\end{proof}

The same proof works if local preprocessing leaves several
addresses for one label, provided each label has a specified
surviving witness and \eqn{kill} holds on all compatible mixtures
of these witnesses. This is an additional hypothesis in the
presence of arbitrary cancellations between different assignments.
The proof in Section~\ref{sec:cycle} for fixed
linear maps needs no pointwise condition on individual assignments.

\section{A weighted family of graph tensors}\label{sec:family}

We give an application in which the number of copies of one
graph may grow exponentially. We use the public direct-sum
convention of \cite[Section~5]{Cui} and specify the supply here.

Fix $m=2^k\ge4$ sites at the leaves of a complete binary tree.
Each pair $e$ of distinct leaves has multiplicity $a_e$, determined
by the depth $t$ of its lowest common ancestor, with the root at
depth zero. Set
\[
         q=2^{m-1},\qquad a_0=2,\qquad a_t=8^t\quad(t>0).
\]
A word of length $n$ is an ordered list of $n$ pairs, each with
one of its multiplicity labels. Its graph tensor $T_w$ has
alphabet size $q$ on every edge occurrence. The word is a public
direct-sum index. For a nontrivial leaf cut $b$ let $h_b(w)$ be
the number of crossing edges. Put
\[
           K_n=\sum_w q^{\min_b h_b(w)} .
\]
The price of one word is its minimum cut dimension. In particular
it bounds the size of any diagonal in that word, by flattening
across the minimizing cut.

Partition words with the same labeled pair counts into batches.
The counts ignore the multiplicity labels on the individual pairs. A batch of size $J$ may use the construction defining
$P(T_w,J)$, with its own order of the sites and its own weights
and nodes. Let $R_n$ be the maximum sum of the resulting diagonal
sizes over all such partitions. Different batches may always use
disjoint output labels. We do not allow cancellation of off-diagonal
entries between batches.

\begin{theorem}\label{th:family}
For some $c_m>0$ and all sufficiently large $n$,
\begin{equation}\label{eq:mainapp}
         R_n/K_n \le O_m(2^{-c_m\log^*n}).
\end{equation}
If $R_n/K_n\ge n^{-C}$ along an infinite sequence, then there are
integers $M=2^{\Theta_m(n)}$ along that sequence with
\[
                        \RS(M)\ge M^2/(\log M)^{O_{m,C}(1)} .
\]
\end{theorem}

The rate in \eqn{mainapp} rules out a fixed positive fraction.
It leaves an inverse-polynomial fraction undecided, even within
this class. The unrestricted rational subrank of the direct sum
allows additional cancellations.

\subsection{Balancing the tree cuts}
Suppress the degree-two root and let $\mathcal B$ consist of
the $2m-3$ tree cuts. For one word write
\[
        t_w=\min_{b\in\mathcal B} h_b(w),\quad
        r_w=\max_{b\in\mathcal B} h_b(w)-t_w,\quad
        k_w=q^{t_w}.
\]
We include the counting argument for the estimates we need.

\begin{lemma}\label{lem:tail}
Let $Z=m^4/4$. Uniformly for $B\ge0$,
\begin{align}
 K_n&=\Theta_m\bigl(Z^n n^{-(m-2)}\bigr),\label{eq:price}\\
      \sum_{w:r_w>B} k_w &\le O_m(2^{-B/4})K_n,\qquad
                  \sum_w k_w \le O_m(K_n).\label{eq:tail}
\end{align}
\end{lemma}
\begin{proof}
Give the central tree edge weight $1/(m-1)$ and every other
edge weight $1/(2m-2)$, obtaining a probability vector
$(\theta_b)_{b\in\mathcal B}$. For a pair $e$, write $D_e$ for
its tree distance in these weights. At depth $t$ this is
$(k-t)/(m-1)$. Give pair $e$ probability
$p_e=a_e q^{D_e}/Z$. The numerators are $2m$ at depth zero and
$m4^t$ at depth $t>0$. There are $m^2/2^{t+2}$ pairs at depth
$t$, proving the normalization.

Every tree cut has probability $2/m$. In fact a depth-$u$ subtree
has $m/2^u$ leaves, each with total exterior numerator
$m^2 2^{u-1}$, for $1\le u\le k$. Put $c=2/m$.
Every other cut has probability at least $3c/2$. To see this,
color by the cut and choose a deepest node with both colors.
Its two children are monochromatic of opposite colors. For a
nonroot node the weight between the two children is $c/2$ by
subtracting its cut from the child cuts. Each exterior leaf sees
the children with equal weights. Another $c/2$ crosses between
the node and the exterior. If the node is the root the cut is
the central split. This first proves a lower bound $c$ for all
cuts. In a nontree cut both exterior colors occur. Cutting off
each of these two color classes separately and adding gives at
least $2c$, of which $c$ goes to the node. Hence their mutual
weight is at least $c/2$, proving the gap.

Let $X$ be the vector of counts from $n$ independent draws from
$p$. Treat $h_b,t_w,r_w$ as functions of these counts. Changing
measure, for any condition $D$ on the counts,
\[
 \sum_{w:D} k_w
 =Z^n\mathbb E_p\bigl[\oo_D q^{t_w-\sum_b\theta_b h_b}\bigr],
 \qquad
       q^{t_w-\sum_b\theta_b h_b}\le 2^{-r_w/2}.
\]
Here the weighted sum runs over tree cuts. Fix a tree cut $b_0$.
The $r=2m-4$ coordinates of $Y=(h_b-h_{b_0})_{b\ne b_0}$
are independent linear forms on the space of count deviations
with sum zero. Indeed any dependence gives a combination of
difference rows constant on pairs, hence zero by its mean under
$p$. Tree path incidence rows are linearly independent. With
formal edge weights, a pendant weight is recovered as half
the sum of the distances from that leaf to leaves in the other
two branches at its neighbor minus the distance between those
leaves. For an internal edge take leaves in the four adjacent
branches. Half the difference between a cross-pair sum of
distances and the same-side pair sum recovers the edge weight.

With $e_0=\binom m2$ and $D_0=e_0-1$, Stirling's formula gives
\[
  \Pr(X=x)\le C n^{-D_0/2}
               \exp(-c'\|x-np\|^2/n).
\]
Here and below constants may depend on $m$. For completeness,
when every $x_e\ge np_e/2$ the prefactor follows directly by
Stirling, and the exponent is bounded using the positive Hessian
of $\sum y_e\log(y_e/p_e)$ on the simplex. Outside that region
the same entropy is bounded away from zero, so the polynomial
factor can be absorbed by decreasing $c'$. Within distance
$O(\sqrt n)$ of $np$ every admissible count vector has mass at
least a constant times $n^{-D_0/2}$.

On each fiber of $Y$, some $D_0-r$ coordinates determine the
others. Summing the Gaussian bound over those integer coordinates
gives $\Pr(Y=y)=O(n^{-r/2})$ uniformly. For $r_w=j$ there are at
most $(2j+1)^r$ possibilities for $Y$. Summation with the factor
$2^{-j/2}$ gives an upper bound $O(2^{-B/4}Z^n n^{-r/2})$ for
the tail and $O(Z^n n^{-r/2})$ for the full sum.

For the matching lower bound on $K_n$, round $np$ to integers
with total $n$ and bounded error. Add integer combinations of
$D_0-r$ independent integral vectors in the common kernel of
$Y$ and the total-count row. These exist by rational elimination.
Use coefficients from $0$ to $\lfloor\sqrt n\rfloor$. The resulting
vectors are nonnegative for large $n$, have $r_w=O(1)$, and stay
within $O(\sqrt n)$ of $np$. The gap for nontree cuts implies
that the minimum over all cuts is then $t_w$. Their combined
mass is $\Omega(n^{-r/2})$, and the change-of-measure factor
is bounded below by a positive constant there. This proves
both claims since $r/2=m-2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:family}]
Call a word good when $r_w\le B$, with $0\le B\le n/m$.
At any trivalent vertex of the tree, group sites by the three
branches. If the numbers of edges between the three pairs of
groups are $x,y,z$, the three cuts have sizes $x+y,y+z,z+x$.
Consequently
\[
   t_w\le 2\max(x,y,z)\le t_w+2B,\qquad
         t_w\ge 2n/m-B.
\]
The last bound follows by averaging over the leaf cuts. Put
$M=q^{\max(x,y,z)}$. Thus $M^2\le q^{2B}k_w$ and
$M\ge q^{n/(2m)}$.

Take a batch of $J$ good copies and set $Q_0=16J+2$. By
Corollary~\ref{cor:graph} its contribution is at most
\[
          36J k_w q^{2B}\rho(MQ_0).
\]
Every other batch contributes at most $Jk_w$ by flattening.
Since $J\le(\sum_e a_e)^n$, some constant $D_m$ gives
$MQ_0\le 2^{D_m n}$. With
\[
  \rho_n=\max_{q^{n/(2m)}\le t\le2^{D_m n},\ t\in\mathbb N}
                       \rho(t)
\]
we obtain from \eqn{tail}
\begin{equation}\label{eq:finite}
       R_n/K_n \le C_m'\bigl(2^{-B/4}+q^{2B}\rho_n\bigr).
\end{equation}
By \eqn{rs}, $\rho_n\le O_m(2^{-c'\log^* n})$ for some $c'>0$.
Take $B$ a sufficiently small positive multiple of $\log^*n$.
This proves \eqn{mainapp}. If instead $R_n/K_n\ge n^{-C}$, take
$B=4(C+1)\log_2 n$. Then \eqn{finite} forces
$\rho_n\ge n^{-O_{m,C}(1)}$. A maximizing $t$ gives the
asserted sequence of sizes.
\end{proof}

\section{Removing interpolation by changing the length}\label{sec:transfer}

Let $M_n$ be the sum of the largest induced matching sizes in
the separate words of length $n$. Thus $M_n\le R_n$ by taking
batches of size one. The next comparison concerns this same
family of graph tensors, with no auxiliary graph in the conclusion.

\begin{theorem}\label{th:length}
For constants $A_m,B_m>0$ and each $n\ge1$, there is an integer
$N$ with $n\le N\le A_m n$ such that
\begin{equation}\label{eq:transfer}
         \frac{M_N}{K_N}\ \ge\
         \frac{1}{B_m n}\frac{R_n}{K_n}.
\end{equation}
Consequently an inverse-polynomial fraction is possible along
an unbounded sequence for one of these two constructions if and
only if it is possible along such a sequence for the other.
\end{theorem}

There are two points to the argument. We distribute a cyclic
coordinate over several cycles to match the frequencies of the
tilted measure. We then compare the exact numbers of words of
two types. This comparison avoids paying separately for the
probability of the added type.

\subsection{A balanced list of cycles}
Fix a planar embedding of the binary tree. Its cyclic leaf order
gives a Hamilton cycle, called a contour. Each tree cut crosses
a contour twice. Apply all rooted tree automorphisms to one
contour, with repetitions, obtaining $\Gamma_1,\ldots,\Gamma_g$.
Put $b=mg$. The vector of pair counts in this list is
\begin{equation}\label{eq:counts}
                             B_e=b p_e .
\end{equation}
Indeed the normalized counts are constant on pairs of any one
depth and every tree cut has normalized size $2/m$. These
properties determine all counts. At a nonroot internal node the
number of pairs between the two children is half the sum of their
two cut counts minus half the parent cut count. At the root it
is the central cut count. The distribution $p$ in
Lemma~\ref{lem:tail} has precisely these properties.

\begin{lemma}\label{lem:manycycles}
Suppose a batch of $J$ copies of $T_w$ yields $R$ labels by the
operations of Section~\ref{sec:coordinate}. There is a nonnegative
integer $t=\log_q(J)/g+O_m(1)$ such that on adding $t$ copies of
each contour to $w$ the resulting graph has an induced matching
of size at least $c_m J R$, where $c_m>0$.
\end{lemma}
\begin{proof}
Use the construction of Theorem~\ref{th:coordinate} at
$Q_0=8(m-1)J+2$. It retains at least $R/2$ old labels and the congruence condition
for their compatible mixtures.
Take representatives $a_i(l)\in[0,Q_0-1]$ of the first $m-1$
increments and put $a_m(l)=-\sum_{i<m}a_i(l)$ at the
distinguished site.

Fix distinct primes $\pi_1,\ldots,\pi_g$, put $D=\prod_j\pi_j$,
and take the least $t\ge0$ with
\[
                   q^{gt}\ge DmQ_0.
\]
Write $b_j$ for the largest power of $\pi_j$ at most $q^t$,
allowing $1$. Their product $P$ satisfies
\[
                 mQ_0<P\le q^{gt}< q^g DmQ_0.
\]
In the bundle of $t$ copies of $\Gamma_j$ one may therefore use
an alphabet $\ZZ/b_j$ on each edge.

On each contour take successive increments $a_i(l)$ at the
corresponding sites in its own cyclic order, reduced modulo
$b_j$. The sum is zero and the start is free. Keep all $P$
choices of starts. In a mixed selection of labels the sum
$\sum_{i<m}a_i(\sigma_i)+a_m(l)$ must vanish modulo each $b_j$.
Its absolute value is less than $mQ_0$, so coprimality forces
integer equality to zero. Reduction modulo $Q_0$ gives the old
congruence. When the old addresses agree on a support term all
old labels must therefore coincide. Every start agrees as well,
by following its contour. This is an induced matching with at
least $PR/2$ terms.
\end{proof}

\subsection{An exact comparison of multiplicities}
Let $H_n(x)$ be the number of labeled words of pair counts $x$,
and $p_n(x)$ the multinomial probability of those counts.
Write $\bar h(x)=\sum_j\theta_j h_j(x)$ over tree cuts.
Then
\begin{equation}\label{eq:countword}
          H_n(x)=Z^n q^{-\bar h(x)} p_n(x).
\end{equation}
The following bound holds for every $x$, including boundary
points of the count simplex.

\begin{lemma}\label{lem:prob}
For $N=n+bt$ and $n\ge1$,
\[
              p_N(x+tB)\ge (n/N)^b p_n(x).
\]
\end{lemma}
\begin{proof}
For one step,
\[
 \frac{p_{n+b}(x+B)}{p_n(x)}
  =\frac{\prod_{j=1}^b(n+j)}
         {\prod_e\prod_{j=1}^{B_e}((x_e+j)/p_e)} .
\]
By \eqn{counts} and the weighted arithmetic-geometric mean
inequality the denominator is at most
\[
        \left(\prod_e ((x_e+B_e)/p_e)^{p_e}\right)^b
                \le(n+b)^b .
\]
The numerator is at least $n^b$. Iteration telescopes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:length}]
For each type $x$ select a batch maximizing the ratio $R/J$
in an optimal partition. Its ratio is at least the average
number of labels per copy of that type. Hence
\[
              \sum_x H_n(x)\frac{R_x}{J_x}\ge R_n .
\]
For the chosen batches use the lengths $t_x$ of
Lemma~\ref{lem:manycycles}. There are $O_m(n)$ possibilities,
since the total number of labeled words is exponential in $n$.
Fix $t$ on which the sum is at least a constant times $R_n/n$,
and put $N=n+bt$. In particular $N=O_m(n)$.

For these types, the new counts $x+tB$ are distinct. Each
has $\bar h(x+tB)=\bar h(x)+2gt$. By Lemma~\ref{lem:prob}
and \eqn{countword},
\[
           H_N(x+tB)\ge c_m Z^{bt}q^{-2gt}H_n(x).
\]
Each such word admits the matching of
Lemma~\ref{lem:manycycles}, and $q^{gt}=O_m(J_x)$. Consequently
\[
      M_N\ge c_m' Z^{bt}\sum_{x:t_x=t} H_n(x) R_x/J_x
             \ge c_m'' Z^{bt}R_n/n .
\]
By \eqn{price} the ratio $K_N/K_n$ is at most a constant times
$Z^{bt}$. This proves \eqn{transfer}. The reverse implication
for sequences follows from $M_n\le R_n$.
\end{proof}

\subsection{Bounds at all lengths}
Write $D_R(n)=\log_2(K_n/R_n)$ and $D_M(n)=\log_2(K_n/M_n)$.

\begin{corollary}\label{cor:all}
For fixed $0<\gamma<1$, the two losses have the same lower limit
after division by $n^\gamma$. Moreover
\[
 \begin{aligned}
     D_R(n)=O(n^\gamma)&\ \Longleftrightarrow\ D_M(n)=O(n^\gamma),\\
     D_R(n)=o(n^\gamma)&\ \Longleftrightarrow\ D_M(n)=o(n^\gamma),\\
     D_R(n)=O(\log n)&\ \Longrightarrow\ D_M(n)=O((\log n)^2).
 \end{aligned}
\]
Suppose a construction giving the bound on $D_R(n)$ uses at
most $2^{O(n^\eta)}$ copies per batch for some $0<\eta<1$.
Then the logarithmic conclusion improves to $D_M(n)=O(\log n)$.
Under this extra condition a bound $c n^\gamma+o(n^\gamma)$
also transfers with its leading constant.
\end{corollary}
\begin{proof}
Since $N\ge n$, the lower-limit claim follows immediately from
\eqn{transfer} and $D_R\le D_M$. For all-length statements, use
the supermultiplicativity $M_{u+v}\ge M_u M_v$ given by
concatenation and the product of induced matchings. Put
$E(v)=\log_2(Z^v/M_v)$, a nonnegative subadditive function.
By \eqn{price}, $E(v)=D_M(v)+O_m(\log(v+1))$.

For a large remaining length $v$, apply Theorem~\ref{th:length}
at $n=\lfloor v/A_m\rfloor$. This produces a block $N\le v$
of size at least $v/(2A_m)$ with
$E(N)\le D_R(n)+O_m(\log v)$. Iterate until the remainder is
bounded. The remainder decreases geometrically. The power bounds
follow by geometric summation, using an arbitrarily small leading
constant on all sufficiently large blocks for the little-$o$
assertion. The logarithmic bound follows by summing at most
$O_m(\log v)$ terms of size $O(\log v)$. 
Under the extra condition the proof of Theorem~\ref{th:length}
gives $N-n=O(n^\eta)$. Choose $n=\lfloor v-C v^\eta\rfloor$
with $C$ sufficiently large. The new remainder is then
$O(v^\eta)$, so its logarithm is at most $\eta'\log v$ for any
fixed $\eta'$ between $\eta$ and $1$, once $v$ is large. The
logarithmic errors now form a geometric series. For a power
bound, the first block costs at most $cv^\gamma+o(v^\gamma)$
and the remainder costs $O(v^{\eta\gamma})$ by the bound already
proved.
\end{proof}

\section{Explicit coordinate lower bounds}\label{sec:construct}

We next put the extra cycle edges inside a prescribed length,
including their cost in the count of words. All logarithms in
this section have base two.

\begin{theorem}\label{th:construction}
For the same supply of pairs, pure coordinate selections at every
sufficiently large length satisfy
\[
  \log\frac{K_n}{M_n}\ \le\
  \begin{cases}
  \sqrt{\tfrac32\log(16/7)n}+O(\log n),&m=4,\\[2pt]
  2.080\sqrt n+O(\log n),&m=8,\\[2pt]
  2.616\sqrt n+O(\log n),&m=16,\\[2pt]
  \sqrt{8(m-1)n/m}+O_m(\log n),&m\ge32.
  \end{cases}
\]
\end{theorem}

\subsection{A volume estimate}
Write $s=m/2$, $D=s^2$, and $r_e=s^3p_e$. Thus $r_e=1$ across
the central cut and $r_e=2^{2t-1}$ on a pair of depth $t>0$.
Every site sees $D$ scalar coordinates. We use a family of
integral matrices $L_e$ with $r_e$ rows and $D$ columns, subject
to three requirements.
\begin{enumerate}
\item At each site the matrix obtained by stacking its incident
$L_e$ is invertible.
\item A nonnegative integer quadratic form $E$ on the edge
coordinates is the sum of integer quadratic forms evaluated
at individual sites. Its real zero space is precisely the image
of $x\mapsto (L_e x)_e$.
\item There is a positive definite $D$ by $D$ matrix $S$ such
that $C_e=L_e S L_e^\top$ is positive definite with determinant
at most one for every $e$.
\end{enumerate}
Put $C=-\frac12\log\det S$ and suppose $C>0$.

Use $a r_e$ edge occurrences of pair $e$ and put
$b=(m-1)a$. We want $h$ successive columns of integers on each
edge. Set
\[
            L=(2\pi \mathrm e)^{-1/2}2^{b/h}
\]
where $\mathrm e$ is the base of the natural logarithm. We work
with $h\to\infty$ and $h/L\to0$. Use only edge matrices
$Y_e\in\ZZ^{r_e\times h}$ with
\begin{equation}\label{eq:ell}
                  \operatorname{tr}(Y_e^\top C_e^{-1}Y_e)
                         \le h r_e L^2.
\end{equation}

Every such alphabet fits. In fact, placing a unit cube about
each lattice point only enlarges $L$ to $L+O_m(1)$ in
\eqn{ell}. The volume formula for a ball of dimension $hr_e$
and Stirling's formula bound the count by
\[
    O_m(h^{-1/2})\exp(O_m(h/L))\,
          2^{br_e}(\det C_e)^{h/2}
                         \le 2^{br_e}=q^{ar_e}.
\]
All matrices in the construction depend only on $m$.

Consider integer matrices $X\in\ZZ^{D\times h}$ for which
$Y_e=L_e X$ satisfies \eqn{ell} on every edge. Their number is at
least
\begin{equation}\label{eq:manyX}
                     h^{-O_m(1)}2^{Db-Ch}.
\end{equation}
To see this, first take $X=L S^{1/2}U$ over the reals.
For the $D$ rows of $U$ require squared lengths in
$[h-2D-2,h-2D-1]$ and pairwise inner products of absolute value
at most one. Then $UU^\top\preceq(h-D-2)I$. The rows of
$C_e^{-1/2}L_e S^{1/2}$ are orthonormal. Thus \eqn{ell} holds
with slack at least $(D+2)r_e L^2$, enough to round all entries
of $X$ to nearest integers. The change on the left is
$O_m(hL+h)$ by Cauchy--Schwarz.

To bound the volume of eligible $U$, at row $j+1$ take an
orthonormal basis of the span of the first $j$ rows. Restrict
each of the corresponding coordinates to absolute value at most
$1/(2D\sqrt h)$. This ensures the inner product conditions.
The shell in the remaining $h-j$ dimensions has squared radii
$h-O_m(1)$ separated by one. Subtracting the two ball volumes
and using Stirling gives a lower bound
$h^{-O_m(1)}(2\pi\mathrm e)^{h/2}$ for the volume at each step,
including the restricted coordinates. The rows are independent
by the diagonal dominance of their Gram matrix. Multiplying
these estimates and using the Jacobian
$L^{Dh}(\det S)^{h/2}$ proves \eqn{manyX}, since each rounded
matrix has a preimage of volume at most one.

\subsection{Charging the cycles}
Use the $X$ in \eqn{manyX} as labels. Each site recovers $X$
from its own coordinates and keeps only the addresses of these
labels. For every assignment of the edge symbols let the energy
be the sum of $E$ over the $h$ columns. It is an integer in
$[0,c h2^{2b/h}]$ by \eqn{ell}, for a constant $c$ depending
only on the fixed matrices. It is a sum of site contributions.
Energy zero implies that all sites recover the same $X$.

For a prescribed $n$ set $b_*=(m-1)n/s^3$ and take $h$ a
nearest integer to $\sqrt{2b_*/C}$. Use the primes from
Lemma~\ref{lem:manycycles} and choose the least nonnegative
$t$ satisfying
\[
                 q^{gt}\ge \Bigl(\prod_j\pi_j\Bigr)
                                      (1+c h2^{2b_*/h}).
\]
Reserve $mgt$ edges for $t$ copies of each contour. Set
\[
             a=\left\lfloor\frac{n-mgt}{s^3}\right\rfloor,
             \qquad n'=s^3a+mgt .
\]
Here $mgt=O_m(\sqrt n)$, $b\le b_*$ and $b=b_*-O_m(\sqrt n)$.
In particular the hypotheses on $h,L$ hold. Ignore the bounded
number $n-n'$ of remaining positions for the moment.

On contour $j$ use the alphabet of size $b_j$ from
Lemma~\ref{lem:manycycles}. Use each site's energy contribution
on a true label as its increment, reduced modulo $b_j$. Their
sum is zero. Keep all starts independently across the contours.
Any mixed assignment surviving these coordinate selections has
energy divisible by $P=\prod b_j$. Since $P>c h2^{2b_*/h}$,
the energy vanishes. All labels agree, and each start is then
unique given any one incident symbol on its contour. This gives
an induced matching of size at least
$P h^{-O_m(1)}2^{Db-Ch}$.

The new type is exactly $n'p$, by \eqn{counts}. Each word
of this type has the same matching. There are at least
$n^{-O_m(1)}Z^{n'}q^{-2n'/m}$ such words by
\eqn{countword} and Stirling. Since $Db=2(m-1)s^3a/m$ and
$\log P=gt\log q-O_m(1)$, multiplication gives
\begin{align}
          \log(K_n/M_n)
               &\le Ch+gt\log q+O_m(\log n) \notag\\
               &\le 2\sqrt{2Cb_*}+O_m(\log n).\label{eq:cost}
\end{align}
Here we append a fixed string of $n-n'$ edges, retaining one
symbol at each extra position. This only changes the upper
bound for the logarithmic loss by $O_m(1)$.

\subsection{Four sites}
Call the two pairs of siblings $A,B$ and $C,D$. Write the
central variables on $AC,BD,AD,BC$ as $a,b,c,f$ in this
subsection. The two remaining edges carry
\[
          u=(a+f,b+c)\text{ on }AB,\qquad
          v=(a+c,b+f)\text{ on }CD .
\]
Each site recovers the four variables by subtraction.
The sum of squares of the four residuals is a sum of local
quadratic forms. For instance the cross products among central
variables are $af,bc,ac,bf$ and can be evaluated at $C,D,A,B$,
respectively. Use the covariance matrix
\[
 S=\begin{pmatrix}
   1&0&-3/8&-3/8\\
   0&1&-3/8&-3/8\\
   -3/8&-3/8&1&0\\
   -3/8&-3/8&0&1
 \end{pmatrix}.
\]
It has eigenvalues $1,1,1/4,7/4$. Each central variable has
variance one, and each of $u,v$ has covariance with diagonal
$5/4$ and off-diagonal $-3/4$, of determinant one.
Thus $C=\frac12\log(16/7)$, giving the first bound of
Theorem~\ref{th:construction} by \eqn{cost}.

\subsection{Larger binary trees}
Write $s=2^r$. Index the leaves in each half by $r$ bits in
order from its root. Use the $s^2$ central edge variables
$x_{ij}$ as parameters. Work separately on each column on
the left, and on each row on the right. The construction is
the same in both halves. For an opposite leaf with index $k$ write
$y_i=x_{ik}$ on the left and $y_i=x_{ki}$ on the right.

For this $k$ index the leaves in the chosen half by cube points
$\xi\in\mathbb F_2^r$ via
\[
     i(\xi)=\sum_{t=1}^r\xi_t u_{k,t},\qquad
     u_{k,t}=(0,\ldots,0,1,k_{t+1},\ldots,k_r),
\]
where the $1$ is in position $t$. This is a triangular change of
basis. Start the list at $\xi$ with $U_\xi^{(0)}=(y_{i(\xi)})$.
For $t=1,\ldots,r$ pair $\xi$ with $\xi'=\xi+e_t$ when
$\xi_t=0$. On the edge between their leaves put the block
\[
        V_{\xi,t}=U_\xi^{(t-1)}
           +(-1)^{\xi_1+\cdots+\xi_{t-1}} U_{\xi'}^{(t-1)} .
\]
Append that same block to both lists. These formulas specify the
linear encodings once and for all. Each endpoint can recover
the other old list by signed subtraction. After step $t$ it
therefore recovers all variables on its subcube in directions
$1,\ldots,t$. This gives an integral inverse at every step.

A physical pair of depth $t$ has difference $u_{k,t}$ for
exactly $2^t$ choices of $k$, since only its suffix after bit $t$
is prescribed. For each such $k$ it carries a single block of
length $2^{t-1}$. Its width is thus $2^{2t-1}=r_e$ as required.

For arbitrary inputs form the lists by concatenating the actual
incident symbols. Use the sum of the squared residuals of all
block equations as energy. A zero enforces every equation in
order. In the expansion only the products between the two old
lists in one equation could involve disjoint edges. In their
first coordinate the variables share the opposite leaf $k$.
For a coordinate appended at step $p<t$, replace the pair
$\xi,\xi'$ by $\xi+e_p,\xi'+e_p$. The two variables at that
coordinate are unchanged because their blocks were appended at
both ends. Their product changes sign in the expansion and
cancels. The pairing has no fixed points. Hence the energy is
a sum of local integer forms, even on inputs that violate the
block equations.

Take $S=\frac12 I_D$. At step $t$ the two old lists are
unimodular transforms of disjoint subvectors of the parameters.
In the order of the first $t-1$ bits their matrices are identical,
say $R$, because all earlier signs depend only on earlier bits.
The new block therefore has covariance $RR^\top$, of determinant
one. Different blocks on one physical edge use disjoint columns
or disjoint rows, so their joint covariance has determinant one
as well. Central edges have variance $1/2$. Thus $C=D/2$.
Substituting in \eqn{cost} proves the last bound of
Theorem~\ref{th:construction}.

\subsection{Changing the signs at eight and sixteen sites}
We record a refinement with exact rational certificates.
In the preceding recursive construction, at each step replace
the sign on the \emph{first} coordinate by $-1$, regardless of
$\xi$. Keep the old sign on all other coordinates. The integral
recovery argument is unchanged. The altered products of old
symbols involve a pair of central variables with a common endpoint.
The cancellations for every appended coordinate still hold.

Allow the following relaxation of requirement (3).
For each depth $t$ require
\begin{equation}\label{eq:layer}
         \prod_{e:\operatorname{depth}(e)=t}
                     \det(L_e S L_e^\top)\le1.
\end{equation}
This is sufficient in \eqn{cost}. Round $h$ to a multiple of
$g$, the number of tree automorphisms. Use equally many columns
with each tree automorphism relabeling the sites. The automorphisms act
transitively on pairs at any one depth, so the product of
the $h$ covariance determinants for every physical edge is at
most one. In \eqn{ell} use the corresponding inverse matrix on
each column, summing to the same bound $hr_eL^2$. The cube
argument still applies, since there are only finitely many
matrices. For the lower bound impose the shell conditions on
each group of $h/g$ columns separately. These bounds add to
\eqn{ell}, and \eqn{manyX} incurs only a polynomial factor.

\begin{proposition}\label{prop:improved}
For $m=8$ and $m=16$ respectively, the coefficient of $\sqrt n$
in the coordinate upper bound for $\log(K_n/M_n)$ can be taken
to be $2.080$ and $2.616$.
\end{proposition}
\begin{proof}
Use the sign modification and the two rational matrices in
the accompanying file \Lean{covariance.json}. Their common
denominator is $10^6$. Rows and columns are in lexicographic order
on $(i,j)$ for the central parameters $x_{ij}$, with binary strings
read most significant bit first. The array named \Lean{upper}
stores the upper triangle, starting with the diagonal entry of
each row. Write $S=U/10^6$.

The following are integer upper bounds on $10^6$ times the
products in \eqn{layer}, starting with the central pairs.
\[
\begin{array}{c|c|rrrr|c}
 m&D&0&1&2&3&\text{strict upper bound on }C\\
 \hline
 8&16&999890&999908&999766& &618/125\\
 16&64&999548&999558&999078&998197&2919/100
\end{array}
\]
For reproducibility, the following procedure specifies all
checks in \Lean{areas.py}. Use fraction-free elimination on $U$,
checking each leading principal minor is positive. Construct
the matrices $L_e$ by the recurrence, with the indicated sign
change. At each depth multiply the integer determinants
$\det(L_e U L_e^\top)$ and divide by $(10^6)^{\sum_e r_e}$,
where the sum is at that depth. Round upwards after multiplying
by $10^6$. For each proposed upper bound $a/b$ on $C$, check
\[
                  2^{2a}\det(U)^b>(10^6)^{Db}.
\]
These comparisons involve only integers. Applying \eqn{cost}
gives the claimed bounds, since $8(a/b)(m-1)/s^3$ is strictly
less than the square of the respective coefficient.
\end{proof}

\section{A sharp determinant inequality at four sites}\label{sec:weighted}

The coefficient at four sites comes from $\det S=7/16$.
We now prove a determinant bound that allows both averaging and
correlation between columns. The integrality of the encodings
will be important.

Use the notation of Section~\ref{sec:construct} with $m=4$.
Only requirements (1) and (2) are imposed on the integral
matrices. Require the quadratic form to be nonnegative on all
real inputs. For positive definite $S$ set
\[
        \delta_e=\det(L_e S L_e^\top),\qquad
        V=\prod_{e\text{ central}}\delta_e,\quad
        W=\delta_{AB}\delta_{CD}.
\]

\begin{theorem}\label{th:weighted}
Every such projection satisfies
\begin{equation}\label{eq:weighted}
             \det S\le\frac7{16}\, V^{4/7} W^{3/7}.
\end{equation}
For $h$ columns one may use a different projection on each
column and an arbitrary positive definite $4h$ by $4h$ covariance
matrix $S$. Take $L_e$ to be the block diagonal matrix of the
$h$ encodings on edge $e$. Then
\[
             \det S\le (7/16)^h V^{4/7} W^{3/7}.
\]
The constant is attained with $V=W=1$ for every $h$.
\end{theorem}

Thus even the depthwise constraints \eqn{layer} suffice.
The theorem permits arbitrary correlations in $S$. It does not
treat a joint integral encoding that mixes several columns in its
edge maps, or arbitrary coordinate restrictions.

\subsection{Normalization}
The four central rows are independent. Otherwise take two
different valid assignments with the same central coordinates
and exchange their $AB$ blocks. The sums of the two values of
each local quadratic form are unchanged. The new assignments
would both have energy zero, even though sites on opposite sides
recover different parameters. This is impossible.

Let $b$ be the absolute determinant of the four central rows,
so $b$ is a positive integer. Use the central variables in order
$AC,AD,BD,BC$ as parameters and write $T$ for their covariance.
Then $\det T=b^2\det S$ and $V=\prod_i T_{ii}$. In these variables
write the remaining two edge maps as $P/\sqrt b,Q/\sqrt b$,
respectively. All two-row minors of $P$ and $Q$ are integers,
by stacking the original two rows with two central rows and
taking determinants. Write $l_{ij},r_{ij}$ for their minors on
columns $i,j$. Recovery gives
\[
                    l_{12}l_{34}r_{14}r_{23}\ne0.
\]

We shall use a sign condition. Denote the columns by $P_i,Q_i$.
If $l_{13}=r_{13}=0$ then $P_3=\alpha P_1,Q_3=\beta Q_1$
with $\alpha\beta<0$. Indeed the energy is a sum of positive
definite forms in the two residuals. In coordinates consisting
of the parameters and the two residuals, its kernel is the
parameter space and there is no mixed term between the residuals,
since $AB,CD$ are disjoint. The coefficient between parameters
$1,3$ must also vanish by locality. It is a positive multiple
of $\alpha$ plus a positive multiple of $\beta$, and neither
scalar is zero. The same argument applies to $2,4$.
In terms of minors the conditions are
\begin{align}
 l_{13}=r_{13}=0&\ \Longrightarrow\
           (l_{12}r_{12})(l_{23}r_{23})<0,\label{eq:neg}\\
 l_{24}=r_{24}=0&\ \Longrightarrow\
           (l_{12}r_{12})(l_{14}r_{14})<0 .\notag
\end{align}

\subsection{Six minors}
Scale the four columns of both matrices by the same positive
diagonal matrix of determinant one. Let $L,R$ be the squared
norms of the resulting two minor vectors, $H$ their Gram
determinant, and $D$ the absolute determinant of $P,Q$ stacked
together. Thus $D$ is an integer independent of the scaling.
Put $F=LR$.

\begin{lemma}\label{lem:arrange}
One has $F\ge16$. If $D=1$, then $F\ge18$.
If $D=0$, then either $F\ge64$ or $F^4H^3\ge16^7$.
\end{lemma}
\begin{proof}
Before scaling, pair the six integer rows $(l_{ij},r_{ij})$
according to the complementary column pairs
\[
                       (12,34),\quad (13,-24),\quad (14,23),
\]
where $-24$ negates both entries of the row. Write $u_i,v_i$
for the two rows in pair $i$. The scaling multiplies the two
rows in pair $i$ by $\sqrt{x_i},1/\sqrt{x_i}$, respectively.
The Pl\"ucker identities for the two planes and the determinant
expansion give, for a column vector $z=(z_1,z_2)^\top$,
\begin{equation}\label{eq:forms}
          \sum_i (u_i z)(v_i z)=\pm D z_1z_2 .
\end{equation}
In particular the three products of complementary minors in
each column sum to zero and at least one is nonzero. Their sum
of absolute values is an even integer, at least two. The
arithmetic-geometric mean inequality gives $L,R\ge4$.

If $D=1$, we may assume each sum of absolute values is exactly
two, since otherwise $F\ge32$. Call a pair full in a column if
both entries are nonzero. Each column then has two full pairs,
with entries $\pm1$. If the two full pairs coincide in both
columns, the mixed coefficient in \eqn{forms} from these pairs
is even. The other pair must have its two nonzero entries in
opposite rows of different columns. Thus $F\ge(4+x)(4+1/x)$
for some $x>0$. If the columns have different full pairs, the
common full pair still contributes an even integer. At least one
extra entry must occur in a pair full in the other column.
Hence
\[
       F\ge (4+x)(2+x+1/x)=9+6x+4/x+x^2>18 .
\]

Suppose now $D=0$. Put $d_i=|\det(u_i,v_i)|$. The sum
$\sum d_i$ is even by \eqn{forms}, reducing the mixed coefficient
modulo two. The Gram matrix of the two scaled columns is the sum
of the three positive semidefinite matrices
\[
             G_i=x_i u_i^\top u_i+x_i^{-1}v_i^\top v_i .
\]
The square root of the determinant is superadditive on such
two-by-two matrices. For two positive definite summands one may
reduce the first to the identity, when the assertion follows
from the arithmetic-geometric mean inequality on the eigenvalues
of the other. Use continuity at the boundary. Consequently
$\sqrt H\ge\sum d_i$. A sum of at least four suffices.

If all $d_i$ vanish, each nonzero summand in \eqn{forms} is a
nonzero multiple of a square. There are at least two such
summands from pairs $(12,34)$ and $(14,23)$. All their linear
forms must be proportional, since a sum of two nonzero multiples
of independent squares has rank two. If all three are nonzero,
all six rows lie on a common line, and every entry is nonzero.
Each sum of absolute products is then at least four, so
$F\ge64$. Otherwise one of rows $13,24$ vanishes. The four rows
from the two nonzero pairs have products of the same sign,
contradicting \eqn{neg}.

If the $d_i$ are $2,0,0$ in some order, the two singular pairs
give nonzero multiples of independent squares by \eqn{forms}.
Each of their Gram matrices dominates twice the outer product of
a primitive integer row with itself. The two rows are independent
and have determinant of absolute value at least one. The sum of
these Gram matrices thus has determinant at least four. Adding
the remaining pair gives $\sqrt H\ge4$.

It remains to treat $d_i=1,1,0$ in some order. Use the first
unimodular pair as an integral basis of rows. Its term in
\eqn{forms} becomes $z_1z_2$. Write the second pair in this
basis as $(a,b),(c,d)$. Since the third summand has rank at
most one,
\[
              0=1+2(ad+bc)+(ad-bc)^2 .
\]
Thus $ad+bc=-1$ and $\{ad,bc\}=\{0,-1\}$. Exchanging the two
coordinates, interchanging rows within a pair and negating both
rows of a pair as needed, the first two pairs have the form
\[
                 (1,0),(0,1),\qquad (1,0),(k,-1).
\]
Row interchanges just invert the corresponding scaling variables.
Write the integral change back to the original rows as right
multiplication by
$U=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$,
now reusing the four entries with $|\det U|=1$.

If $k=0$, the third pair has a zero row. Each column must have
two full pairs, so the entries of $U$ are nonzero. The integers
$ad,bc$ differ by one and therefore have
the same sign. Hence $ab,cd$ have the same sign. The zero row
must be $13$ or $24$ and we again contradict \eqn{neg}.

Otherwise the third pair has rows $(i,0),(j,0)$ with $ij=-k$.
Both $a,b$ are nonzero since each column has two full pairs.
Write $x,y,z$ for the three scaling variables and $u=\sqrt{xy}$.
Set $A=x+y+zi^2+j^2/z\ge 2u+2$. In the row basis just chosen
the Gram determinant is unchanged, so
\[
 H=A(1/x+1/y)+k^2/(xy)\ge(2+1/u)^2 .
\]
The diagonal entries in the original basis are
\[
        L=Aa^2+c^2/x+(ka-c)^2/y,\qquad
        R=Ab^2+d^2/x+(kb-d)^2/y.
\]
In the product the coefficients of $A/x,A/y,1/(xy)$ are each
at least one. Indeed $ad,bc$ differ by a unit, as do
$a(kb-d),b(ka-c)$ up to sign, and
$c(kb-d)-d(ka-c)=\pm k$. We obtain
\[
       F\ge A^2+A(1/x+1/y)+1/(xy)\ge(2+2u+1/u)^2 .
\]

Apply the weighted arithmetic-geometric mean inequality to the
three terms of $2+2u+1/u$ with weights $(5,5,2)/12$ and to the
two terms of $2+1/u$ with weights $(2,1)/3$. This gives
\[
       (2+2u+1/u)^{12}(2+1/u)^9
          \ge (24/5)^{10}6^2\,3^9>4^{21}.
\]
Taking the power $2/3$ gives $F^4 H^3\ge16^7$.
\end{proof}

\subsection{An inequality for two planes}
Write $P',Q'$ for $P,Q$ after the common diagonal scaling of
Lemma~\ref{lem:arrange}. Let $B,C$ be arbitrary positive definite
two-by-two matrices and $\mu=\sqrt{\det B\det C}$.
We claim
\begin{equation}\label{eq:dual}
 \det(4I+3P'^\top B P'+3Q'^\top C Q')\ge5488\,\mu^{6/7}.
\end{equation}

Take orthonormal bases for the two row planes, using a singular
value decomposition of the matrix of mutual inner products.
Then vectors of different indices are orthogonal, even between
the two bases. Write $\eta_j$ for the squared sine of the angle
at index $j$, $j=1,2$. The two pairs lie in orthogonal
two-dimensional spaces, completed with unused dimensions if
necessary. Comparing volumes and using Cauchy--Binet gives
\[
 \eta_1\eta_2=D^2/F,\qquad
 (1-\eta_1)(1-\eta_2)=1-H/F .
\]
Indeed the first uses the determinant of the four rows stacked
together and the second uses the inner product of their two
minor vectors.

Let $Y,Z$ be the two-by-two matrices of $P'^\top B P'$ and
$Q'^\top C Q'$ on their respective planes. Their determinants
are $L\det B$ and $R\det C$. We may assume $Y,Z$ are diagonal
in the chosen bases for a lower bound. Here are details of this
reduction. The convexity argument is a special case of
the approach in \cite[Theorem~1.6]{VY}. For $Y$ let
\[
    Y_0=\sqrt{\det Y/(Y_{11}Y_{22})}\,
               \operatorname{diag}(Y_{11},Y_{22}),\qquad
    E=Y_0^{-1/2}Y Y_0^{-1/2}.
\]
The matrix $E$ has equal diagonal entries and determinant one.
Conjugating it by $\operatorname{diag}(1,-1)$ gives $E^{-1}$.
Replace $Y$ by $Y(t)=Y_0^{1/2}E^tY_0^{1/2}$ and treat $Z$
in the same way. The determinant on the left of \eqn{dual} is
even in $t$, by reversing the sign on the second of the two
orthogonal spaces. It is convex in $t$. In fact, diagonalizing the middle
matrices expresses the matrix inside the determinant as a sum of
fixed rank-one positive semidefinite matrices with exponential
coefficients. Cauchy--Binet gives a nonnegative sum of
exponentials. Thus the determinant at zero is no larger than
at one, and the two separate plane determinants are preserved.

Write $x_j=\sqrt{(Y_0)_{jj}(Z_0)_{jj}}$, so that
$x_1x_2=\mu\sqrt F$. Taking the two determinants separately and
using the arithmetic-geometric mean inequality, the left side of
\eqn{dual} is at least
\begin{equation}\label{eq:twoplanes}
            \prod_{j=1}^2(16+24x_j+9\eta_j x_j^2).
\end{equation}

If $D\ge1$, put $t=\sqrt{x_1x_2}$. Applying Cauchy--Schwarz to
the two triples of square roots in \eqn{twoplanes} gives
\[
      \prod_j (16+24x_j+9\eta_jx_j^2)\ge(16+24t+9D\mu)^2 .
\]
By Lemma~\ref{lem:arrange}, $F^7D^4\ge18^7$ since $16^7\cdot 2^4>18^7$.
Use weights $(5,14,2)/21$ on the three terms of the last sum.
Since $t^4=F\mu^2$ we obtain
\[
 (16+24t+9D\mu)^{42}
 \ge\big((336/5)^5\,36^{14}(189/2)^2\big)^2
            F^7 D^4\mu^{18} \ge5488^{21}\mu^{18}.
\]
This proves \eqn{dual}.

If $D=0$, take $\eta_1=0$ and $\eta_2=H/F$. We use
\[
 \begin{aligned}
       16+24x&\ge112(x/4)^{6/7},\\
       16+24y+9\eta y^2&\ge49\, y^{6/7}\eta^{9/49},
 \end{aligned}
\]
with weights $(1,6)/7$ and $(16,24,9)/49$ respectively.
When $F\ge64$, apply the first inequality twice to obtain at
least $112^2(\mu/2)^{6/7}\ge5488\mu^{6/7}$.
Otherwise use the two inequalities in order. The lower bound
is then
\[
         5488\,\mu^{6/7}
              \left(\frac{F^4H^3}{16^7}\right)^{3/49}.
\]
Lemma~\ref{lem:arrange} again gives \eqn{dual}.

\begin{proof}[Proof of Theorem~\ref{th:weighted}]
First consider one column. Take $A=\operatorname{diag}(T_{ii}^{-1})$
and $a=\det A=V^{-1}$. Set
\[
   U=(P T P^\top)^{-1},\qquad V_0=(Q T Q^\top)^{-1},\qquad
   J=4A+3P^\top U P+3Q^\top V_0 Q.
\]
The trace of $T^{1/2}JT^{1/2}$ is $28$. Hence
$\det T\det J\le7^4$. Conjugate $J$ by $A^{-1/2}$ and use
\eqn{dual} with the diagonal scaling $a^{1/8} A^{-1/2}$ and
$B=a^{-1/4}U,C=a^{-1/4}V_0$. Since $\det U\det V_0=b^{-4}W^{-1}$,
this gives
\[
     \det J\ge 5488\,a^{4/7} b^{-12/7} W^{-3/7}.
\]
Dividing by $b^2$ to return to $S$, we obtain \eqn{weighted}
with the extra factor $b^{-2/7}\le1$ on the right.

For several columns let $S_i$ be the Schur complement for block
$i$ given all preceding blocks. Then $\det S=\prod_i\det S_i$.
For each edge, the corresponding Schur complement given only
the preceding edge outputs dominates $L_{e,i}S_iL_{e,i}^\top$.
Indeed the quadratic form of a Schur complement is the minimum
over the preceding coordinates. Restricting those coordinates
to the images of the preceding transposed edge maps can only
increase the minimum. Thus
\[
          \delta_e \ge
          \prod_i\det(L_{e,i} S_i L_{e,i}^\top).
\]
Multiplying the one-column inequalities proves the result.
Independent copies of the four-site construction in
Section~\ref{sec:construct} give equality.
\end{proof}

\subsection{Equality for an individual projection}
One can describe the projections for which equality is attained
in \eqn{weighted} for some positive definite $S$. We use
unimodular changes of parameters, independent signs on the four
central coordinates and unimodular changes in the two remaining
alphabets.

\begin{corollary}\label{cor:equality}
Under these changes, equality is possible precisely when the
central map is the identity and the maps on $AB$ and $CD$ take
the pair sums of two distinct perfect matchings of the four
central variables $(AC,AD,BD,BC)$ that satisfy recovery, namely
excluding $\{\{AC,AD\},\{BD,BC\}\}$ on $AB$ and
$\{\{AC,BC\},\{AD,BD\}\}$ on $CD$.
\end{corollary}
\begin{proof}
Equality forces $b=1$. The transverse case $D\ge1$ in \eqn{dual}
is strict, as is the estimate for $F\ge64$. In the last case of
Lemma~\ref{lem:arrange} the inequality with $4^{21}$ is strict.
Thus $D=0$ and equality requires $F=H=16$, since every other
surviving case gives $F,H\ge16$ separately. In particular
$L=R=4$. Each column of the minor table has exactly two full
pairs with entries $\pm1$ and zeros elsewhere.

It follows that each plane map has two pairs of parallel
columns. Choosing two independent columns as an integral basis
turns it into a pair of signed sums on a perfect matching.
Recovery rules out pairing $1,2$ and $3,4$ on $AB$ and rules out
pairing $1,4$ and $2,3$ on $CD$.
If the two matchings coincide they must both pair $1,3$ and
$2,4$ by recovery. The sign condition then forces independence
of the two rows supported on each pair, contradicting $D=0$.
Two distinct matchings form a four-cycle. Since $D=0$ the four
signed sums have a nonzero common null vector. Its entries all
have the same absolute value. Changing the central signs makes
the vector alternate around this cycle, so all four rows become
sums up to sign.

Conversely, three ordered pairs of matchings satisfy the stated
recovery conditions. Writing $r=(r_1,r_2)$ and $s=(s_1,s_2)$
for the residual vectors on $AB$ and $CD$, each pair admits a
local nonnegative integer quadratic energy with zero space equal
to the parameter image: $r_1^2+r_2^2+s_1^2+s_2^2$ when $AB$
pairs $\{1,4\},\{2,3\}$ and $CD$ pairs $\{1,2\},\{3,4\}$
(Section~\ref{sec:construct});
$r_1^2+r_2^2+s_1^2+s_2^2+(s_1-s_2)^2$ when $AB$ pairs
$\{1,3\},\{2,4\}$ and $CD$ pairs $\{1,2\},\{3,4\}$; and
$r_1^2+r_2^2+(r_1-r_2)^2+s_1^2+s_2^2$ when $AB$ pairs
$\{1,4\},\{2,3\}$ and $CD$ pairs $\{1,3\},\{2,4\}$. In the
latter two cases the cross term $-2s_1s_2$ or $-2r_1r_2$
cancels the nonlocal products of parameters $1,3$ and $2,4$
from the disjoint central edges, and every remaining monomial
involves incident edges. In all three cases relabeling the four
variables in the covariance from Section~\ref{sec:construct}
attains equality in \eqn{weighted} with $V=W=1$.
\end{proof}

This is a statement about attainment. A sequence of positive
definite matrices approaching the bound need not stay in a
compact set after normalization.

\subsection{A sharp integral inequality}
The determinant calculation also bounds the volume when the edge
sets have arbitrary shapes. In the notation for $h$ columns set
$w_e=4/7$ on the central edges and $w_e=3/7$ on $AB,CD$.

\begin{corollary}\label{cor:BL}
For nonnegative integrable functions $f_e$ on the edge spaces,
\begin{equation}\label{eq:BL}
    \int_{\mathbb R^{4h}}\prod_e f_e(L_e x)^{w_e}\,dx
       \le (\sqrt7/4)^h
                    \prod_e\left(\int f_e\right)^{w_e}.
\end{equation}
The best constant uniform over these projections is $(\sqrt7/4)^h$.
\end{corollary}
\begin{proof}
By Lieb's theorem \cite[Theorem~1.9]{BCCT} it suffices to check
positive definite centered Gaussian inputs. The maps are
surjective and their common kernel is zero by recovery.
Write $A_e$ for the Gaussian precision matrices and set
$J=\sum_e w_e L_e^\top A_e L_e$. The square of the quotient of
the integral by the product of norms is
$\prod_e(\det A_e)^{w_e}/\det J$.
Take $S=J^{-1}$. Since $\sum w_e\dim(\operatorname{im}L_e)=4h$,
the weighted arithmetic-geometric mean inequality applied to
the eigenvalues of $A_e^{1/2}L_e S L_e^\top A_e^{1/2}$ gives
\[
           \prod_e(\det A_e\,\delta_e)^{w_e}\le1 .
\]
Indeed the weighted trace sum is $\operatorname{tr}(JS)=4h$.
Theorem~\ref{th:weighted} proves the bound.
Conversely, take $S$ attaining that theorem and put
$A_e=(L_e S L_e^\top)^{-1}$. The same trace identity now
gives $\det J\det S\le1$, so these inputs attain the bound.
\end{proof}

For finite lattice alphabets $\mathcal A_e$ put
$U=[-1/2,1/2]^{4h}$. The translates of $U$ by feasible integer
parameters have disjoint interiors. Apply \eqn{BL} to the
indicators of the enlarged alphabets to obtain
\begin{equation}\label{eq:thick}
 \#\{x\in\ZZ^{4h}: L_e x\in\mathcal A_e\ \forall e\}
       \le(\sqrt7/4)^h
        \prod_e \operatorname{vol}(\mathcal A_e+L_e U)^{w_e}.
\end{equation}
In particular, if the volumes are at most $2^{b r_e+o(h)}$,
there are at most $2^{4b-\frac h2\log_2(16/7)+o(h)}$ parameters.
For the fixed four-site construction the alphabets in \eqn{ell}
meet this condition. Each enlargement increases $L$ by only
$O(1)$, since the edge maps act separately on columns.
For these alphabets the cube estimate gives the corresponding
upper bound with error $O(\log h)$, matching \eqn{manyX}.

The volumes cannot simply be replaced by cardinalities.
For example use the four-site pair sums in every column, freeze
all but one column at zero, and let its four parameters range
independently from $1$ to $2^{b-1}$ for an integer $b\ge1$.
The central alphabets have size at most $2^b$ and the others at
most $2^{2b}$. There are $2^{4b-4}$ feasible parameters, exceeding
$(\sqrt7/4)^h 2^{4b}$ for large $h$.

\section{A sharp loss for quadratic tests}\label{sec:loss}

We can now give a matching converse for the four-site construction
under two explicit conditions. The alphabets must satisfy a
volume bound after enlargement. The tests must reject a change
in one sibling edge even if a later coordinate selection would
discard the changed assignment. We allow a combination of scalar
interpolation and cycles. The converse needs no bound on the
sizes of the integer weights.

\subsection{Distinct values in varying dimension}
We first record an estimate with an absolute constant.
Solymosi and Vu \cite[Section~2]{SV} bound the number of
distances from some point using a recursive estimate on
hyperplanes in fixed dimension. We use the same recursion
principle. A packing argument for the ranks of the values
keeps the constant uniform as the dimension grows. It also
allows indefinite forms.

\begin{lemma}\label{lem:levels}
Let $A$ be a finite subset of $\mathbb R^d$ and $q$ a real
homogeneous quadratic form. Suppose $q(x-y)\ne0$ for distinct
$x,y\in A$. If every $x\in A$ gives at most $T$ distinct values
of $q(x-y)$ as $y$ ranges over $A$, including zero, then
\[
                  |A|\le (2048T)^{d/2+1-1/(d+1)}
                      \qquad(T\ge1).
\]
\end{lemma}
\begin{proof}
Put $N=|A|$. The claim is immediate in dimension zero or for
$N\le1$. Let $m$ be the largest number of points on an affine
hyperplane. If $m>N/16$, apply induction to this hyperplane.
The exponent increases by at least $1/2$ at each step and
$\sqrt{2048}>16$.

Suppose $m\le N/16$. For $z\in A$ let $r_z(x)$ be the rank of
$q(x-z)$ in the increasing list of its values. Encode the ranks
by the binary answers to all threshold comparisons at each
center. Use one threshold just above each distinct value and
below the next, when present. The length $K$ of the binary vector
is at most $NT$. Hamming distance is
$\sum_z |r_z(x)-r_z(y)|$.
The family of binary vectors has VC dimension at most $d+1$.
Indeed after lifting $x$ to $(x,q(x))$ the comparisons are strict
affine inequalities. An arrangement of $k$ hyperplanes in
dimension $d+1$ has at most $\sum_{i=0}^{d+1}\binom{k}{i}$
open regions, by induction on adding the last hyperplane.
Thus $d+2$ comparisons cannot realize every pattern.

Put $\epsilon=32 m^{-1/(d+1)}$. There is a point $x\in A$ and
a set $Y\subseteq A$ of size $l\ge N/m$ whose vectors are at
distance at most $\epsilon K$ from that of $x$. For
$\epsilon\ge1$ this is immediate. Otherwise take a maximal set
with pairwise distances greater than $\epsilon K$. Haussler's
packing bound \cite[Theorem~1]{Hau} gives at most
$(32/\epsilon)^{d+1}=m$ vectors. Indeed the bound for VC
dimension $v\ge1$ is at most
$\mathrm e(v+1)(2\mathrm e/\epsilon)^v$.
The Hamming balls around the maximal set cover the family.

Let $n_{z,j}$ count the $y\in Y$ with $r_z(y)=j$. Two distinct
points have equal value at centers on an affine hyperplane.
The linear part of the difference is nonzero, since otherwise
$q$ would vanish on their difference. Consequently
\[
             \sum_{z,j}n_{z,j}^2\le Nl+ml(l-1)\le2ml^2.
\]
With $\lambda=N/(32m)$, the number of pairs $(z,y)$ with
$|r_z(y)-r_z(x)|<\lambda$ is by Cauchy--Schwarz at most
$\sqrt{N(2\lambda+1)\,2ml^2}\le Nl/2$.
Summing the Hamming distances over $Y$ gives
\[
             N^2/(64m)\le\epsilon K\le32m^{-1/(d+1)}NT .
\]
Hence $N\le2048T\,m^{d/(d+1)}$. Apply induction to the $m$
points and use
$1+\frac{d}{d+1}((d-1)/2+1-1/d)=d/2+1-1/(d+1)$.
\end{proof}

\subsection{Several congruences and a signed filter}
Let $Z\subseteq\ZZ^{2h}$ be a finite alphabet, $h\ge1$.
Let $q_0,\ldots,q_k$ be homogeneous real quadratic forms
taking integer values on $Z-Z$. Choose positive integers
$J_0,m_1,\ldots,m_k$. For each $z\in Z$ let $F_z$ have the form
\eqn{exponential} with $J_0$ terms and $F_z(0)\ne0$.
Assume that for every ordered pair of distinct $z,z'\in Z$,
\begin{equation}\label{eq:replace}
    \left(q_i(z'-z)\equiv0\pmod{m_i}\quad\forall\,1\le i\le k\right)
              \quad\Longrightarrow\quad F_z(q_0(z'-z))=0 .
\end{equation}

\begin{lemma}\label{lem:tests}
With $J_c=\prod_{i=1}^k m_i$ and $J=J_0J_c$ one has
\[
                          |Z|\le(8192J)^{h+1}.
\]
\end{lemma}
\begin{proof}
Take $Z$ nonempty. Its differences generate a lattice $\Lambda$
of rank at most $2h$. All the forms have integral coefficients
in a lattice basis. Indeed, fixing $z_*\in Z$, the generators
$z-z_*$ have integral values and their pairwise polarizations
$q(u)+q(v)-q(u-v)$ are integers. Expanding a quadratic form
on integer combinations proves the assertion.

For any one of these forms $q$ and any modulus $m$, there is a
subgroup of $\Lambda$ of index at most $m^{h+1}$ on which $q$
vanishes modulo $m$. Pad the coordinates with unused variables
to dimension $2h$ if necessary and intersect with the original
coordinate subgroup afterwards. For a prime $p$, a quadratic form
in $2h$ variables over $\mathbb F_p$ has a zero subspace of
dimension at least $h-1$. In more than two variables the number
of zeros is divisible by $p$. To see this, sum $1-q^{p-1}$
over the space. Every monomial has some exponent less than
$p-1$, so its sum vanishes in $\mathbb F_p$. Choose a nonzero
zero $v$, restrict to the kernel of the polar form against $v$
and quotient by its span. The quadratic form descends and the
dimension drops by at most two. Iterate, including for $p=2$.

For $p^{2a}$ use multiples of $p^a$. For $p^{2a+1}$ use $p^a$
times the inverse image of the zero subspace modulo $p$, at
index at most $p^{2ah+h+1}$. Intersect over prime powers and
then over the $k$ forms. The resulting index is at most
$J_c^{h+1}$.

Partition $Z-z_*$ into these cosets and refine by cosets of
$2\Lambda$. This costs at most $2^{2h}J_c^{h+1}$ classes.
In one class $q_0(z'-z)$ is even. By \eqn{replace} and the
nonvanishing at zero it is nonzero on distinct pairs. For each
center the possible values, including zero, number at most $J_0$
by Lemma~\ref{lem:zeros}. Lemma~\ref{lem:levels} now bounds the
class size by $(2048J_0)^{h+1}$. Multiplication proves the claim.
\end{proof}

\subsection{The four-site comparison}
We specify the class of constructions. This also makes precise
what is lost if substitutions are tested only after deleting
coordinates. Fix $\kappa>0$. For the family in
Section~\ref{sec:family} with $m=4$, partition any subset of the
words into batches. A batch consists of $J_0$ words with the same
counts for every leaf pair. Its $n$ edge occurrences are partitioned
as follows.
\begin{itemize}
\item A core has $a\ge1$ occurrences of each central pair and
$2a$ of each sibling pair. Set $b=3a$, so the six capacities
are $2^{b r_e}$ with $r_e=1$ or $2$, respectively.
\item Bundle $i$ consists of $t_i$ copies of one Hamilton
cycle. Its alphabet size $m_i$ satisfies $1\le m_i\le 8^{t_i}$
on each edge. The number $k$ of bundles may be zero.
\item At most seven remaining occurrences use a single fixed
symbol each.
\end{itemize}

Use $h\ge1$ columns as in Theorem~\ref{th:weighted} on the
core. There are $R$ distinct integer parameters $x\in\ZZ^{4h}$.
Their edge symbols $L_e x$ belong to finite alphabets
$\mathcal A_e\subseteq\ZZ^{h r_e}$ of cardinality at most $2^{b r_e}$.
With
$U=[-1/2,1/2]^{4h}$ require
\begin{equation}\label{eq:smooth}
       \operatorname{vol}(\mathcal A_e+L_e U)
                      \le(n+2)^\kappa 2^{b r_e}\qquad\forall e.
\end{equation}
Each parameter can give at most one label per tuple of cycle
starts. As before, each such label selects one address at each
site. The target terms therefore number at most $RJ_c$.

Require the tests to distinguish all replacements of one used
$AB$ symbol by a different used $AB$ symbol, before any address
deletions. More precisely, on the set $Z$ of used $AB$ symbols
the tests satisfy \eqn{replace}, with one quadratic test per
bundle and the $J_0$-term scalar test. This models a cyclic check
by summing local increments modulo $m_i$. The scalar case has
$k=0$. A constant filter $F_z=1$ with $J_0=1$ gives a purely
cyclic test. The forms in \eqn{replace} need not agree.
In particular changing one symbol in a zero of a nonnegative
quadratic form changes the value by a quadratic form of the
difference, since the initial point lies in its kernel.

For a precise upper envelope let $B_n(\kappa)$ be the maximum
sum of $RJ_c$ over batches satisfying these conditions. We do
not require the tests in this maximization to exclude any other
unwanted assignments. This relaxation makes the upper bound
apply to all actual restrictions with the stated data. It is
important that the matching lower bound uses actual restrictions.

\begin{theorem}\label{th:sharp}
For each fixed $\kappa>0$,
\begin{equation}\label{eq:sharp}
       \log_2\frac{K_n}{B_n(\kappa)}
           =\sqrt{\tfrac32\log_2(16/7)n}+O_\kappa(\log n).
\end{equation}
The same formula holds for the largest total number of labels
actually extracted with these data. It holds even if one uses
only cyclic tests and coordinate selections, or only scalar
interpolation without the extra cycles.
\end{theorem}
\begin{proof}
We take logarithms to base two and write $c=\frac12\log(16/7)$.
Consider one nonempty batch and set $\Delta=4b-\log R$.
Recovery at $A$ gives $R\le2^{2b}|Z|$, so $\Delta\ge0$. By
\eqn{thick} and \eqn{smooth}, since $\sum_e w_e r_e=4$ and
$\sum_e w_e=22/7<4$,
\[
               \Delta\ge ch-4\kappa\log(n+2).
\]
Lemma~\ref{lem:tests} gives $2b-\Delta\le(h+1)(\log J+13)$.
Thus
\begin{align*}
   \Delta+\log J
       &\ge \frac{h}{h+1}\Delta+\frac{2b}{h+1}-13\\
       &\ge c(h+1)+\frac{2b}{h+1}-O_\kappa(\log(n+2))\\
       &\ge 2\sqrt{2cb}-O_\kappa(\log(n+2)).
\end{align*}
Put $A_*=8^{\sum t_i}\ge J_c$. The core has minimum cut
dimension $2^{4b}$, and each Hamilton cycle crosses every cut
at least twice. Dividing $J_0 2^{4b} A_*^2$ by $RJ_c$ gives
a logarithmic loss
\[
                D=\Delta+\log J+2\log(A_*/J_c)\ge\log A_* .
\]

If $D\ge3\sqrt n$ the required estimate is immediate.
Otherwise $n=8a+4\sum t_i+O(1)$ implies
$b=3n/8+O(\sqrt n)$. The preceding bound then gives
$D\ge\sqrt{3cn}-O_\kappa(\log n)$. Sum over disjoint batches,
using the actual cut values as upper bounds on the charged
quantities $J_0 2^{4b} A_*^2$.

For cyclic tests use the four-site construction of
Section~\ref{sec:construct}. The alphabets meet \eqn{smooth}
by the volume estimate following \eqn{thick}. The bound on
the energy holds on every assignment of the core alphabets.
In particular the sum of squares is positive under any
nontrivial $AB$ substitution, and smaller than the product of
the coprime moduli. This gives \eqn{replace} with $J_0=1$.
The induced matchings constructed there prove the claimed
lower bound on actual labels.

For scalar tests take $a=\lfloor n/8\rfloor$ without extra
cycles and take $h$ nearest to $\sqrt{2b/c}$. On the core
use the same alphabets. Take $J_0$ one larger than a rounded
upper bound for the integer energy on every assignment, so
\[
       \log J_0\le 2b/h+O(\log n),\qquad
       \log R\ge4b-ch-O(\log n).
\]
The polynomial $\prod_{i=1}^{J_0-1}(X-2^i)$ evaluated at
$X=2^E$ selects energy zero. Expand it to obtain $J_0$ copies,
using the local contributions to $E$ as exponents and the
polynomial coefficients at the final site. This implements an
actual restriction and satisfies \eqn{replace}.
For a fixed padding string the core type supplies at least
$n^{-O(1)}64^{8a}2^{-4b}$ labeled words by \eqn{countword}.
This is exponentially larger than $J_0$, so disjoint full
batches use at least half of those words for large $n$.
Comparison with \eqn{price} gives \eqn{sharp}.
\end{proof}

A congruence check that only eliminates mixtures surviving
the old address selections need not distinguish every
substitution in \eqn{replace}. Likewise, a very sparse
alphabet can violate \eqn{smooth}. Theorem~\ref{th:sharp}
therefore gives no lower bound on $\log(K_n/M_n)$ for the
unrestricted coordinate optimum.

\subsection{What a single substitution misses}
Use one column of Section~8.3 with $a,b,c,f\in\{0,1,2\}$
and both sibling alphabets equal to $\{0,\ldots,4\}^2$. Write
$E$ for the sum of the four squared residuals. Test $E$ modulo
$7$ on one cycle. Every nonzero replacement on $AB$ is rejected,
since a sum of two squares vanishing modulo $7$ has both
entries divisible by $7$. Each of the 81 genuine assignments
admits 24 such replacements.

For a sum of two variables $x,y$, write the received value as
$x+y+r$. Both endpoint addresses are selected exactly when
$x+r,y+r\in\{0,1,2\}$. In particular $|r|\le2$.
The four sums use the pairs of a four-cycle on the four
variables. Let $D_i$ count the choices of $r$ of absolute value
$i$ for each ordered pair $x,y$, starting at zero. Then
\[
  D_0=\mathbf 1\mathbf 1^\top,\qquad
  D_1=\begin{pmatrix}1&1&0\\1&2&1\\0&1&1\end{pmatrix},\qquad
  D_2=\operatorname{diag}(1,0,1).
\]
Summing over the variables around the cycle gives
$\operatorname{tr}((D_0+D_1+D_2)^4)=1665$ assignments using
selected addresses. The only positive multiple of seven that
is a sum of four elements of $\{0,1,4\}$ is seven itself,
with summands $4,1,1,1$. This gives $4\operatorname{tr}(D_2D_1^3)=40$
unwanted assignments. The two-term filter $2^E-128$ kills them
and has value $-127$ on every genuine assignment. After rescaling
we obtain a diagonal of size $81\cdot7=567$ from two copies.
The accompanying \Lean{areas.py} also checks all $50625$
assignments and evaluates both terms using separate local
powers.

\section{An independent finite reduction}\label{sec:area}

We give a second proof of the one-column conclusion under the
original edgewise hypotheses. This route provides a small finite
test and an independent scalar inequality for verification.

\begin{theorem}\label{th:area}
Let $m=4$ and take one projection with the indicated edge
dimensions and a nonnegative quadratic form on all real inputs.
Under requirements (1)--(3) one has
\[
                            \det S\le 7/16.
\]
Equality occurs for the projection in Section~\ref{sec:construct}.
\end{theorem}

The statement concerns the determinant in the volume estimate.
It allows arbitrary integer projection matrices and arbitrary
positive definite $S$. The following proof uses the
individual constraints. Theorem~\ref{th:weighted} covers the more
general depthwise constraints.

\subsection{The finite possibilities}
Suppose $\det S\ge7/16$. Stack any whole collection of edge blocks
with total row count four into a square matrix $D$. By the block
determinant inequality for a positive semidefinite matrix,
\[
             (\det D)^2\det S=\det(DSD^\top)\le1 .
\]
Indeed the determinant of a positive definite block matrix
is the product of successive Schur complement determinants,
each at most the determinant of the corresponding diagonal block.
The singular case follows by continuity. Since $D$ is integral,
its determinant is $0$ or $\pm1$.

The four central coordinates must determine the parameter.
Otherwise take two different valid assignments with the same
central coordinates. Exchange their $AB$ blocks. Every local
energy contribution is unchanged as a pair, so the two new
assignments have energies summing to zero. Both must be valid.
In each new assignment the sites on opposite sides recover
different parameters, a contradiction. Thus the central matrix is unimodular. Use the
central coordinates as parameters, in the order
$AC,AD,BD,BC$, and transform $S$ accordingly. This preserves
its determinant and gives $\operatorname{tr} S\le4$.

Let $P,Q$ be the two matrices for the edges $AB,CD$. For $P$,
its first two columns and its last two columns each form an
invertible pair by site recovery. For $Q$ this holds for columns
$1,4$ and $3,2$. All two-by-two minors are $0$ or $\pm1$, by
stacking with two central rows. Unimodular changes within the
two edge alphabets give
\[
 P=\begin{pmatrix}1&0&a&b\\0&1&c&d\end{pmatrix},\qquad
 Q=\begin{pmatrix}1&f&e&0\\0&h&g&1\end{pmatrix}.
\]
Both $(a,b,c,d)$ and $(e,f,g,h)$, read as two-by-two matrices
in row order, have entries in $\{-1,0,1\}$ and determinant
$\pm1$. There are $40$ possibilities for each.

Write $\xi$ for the central vector and $u,v$ for the two
remaining edge vectors. The energy in the new coordinates has
the form
\[
             (u-P\xi)^\top H(u-P\xi)
                   +(v-Q\xi)^\top K(v-Q\xi)
\]
with positive definite matrices $H,K$. In fact the graph of
$(P,Q)$ is the kernel and $u,v$ never occur at a common site,
so their mixed block is zero. Central coordinates $1,3$ are
also disjoint, as are $2,4$. Therefore the $(1,3)$ and $(2,4)$
entries of $P^\top H P+Q^\top KQ$ vanish. This excludes
\[
      c=g=0,\ a=e,\qquad\text{and}\qquad b=f=0,\ d=h .
\]
For the first case the indicated entry is $a(H_{11}+K_{11})$
with $a=\pm1$. For the second it is $d(H_{22}+K_{22})$
with $d=\pm1$.

Let $l,r$ denote the vectors of the six ordered minors of $P,Q$,
using column pairs in lexicographic order. Put
$A=\|l\|^2$, $B=\|r\|^2$, $z=l\cdot r$. The complete check is
as follows. Loop over the $40^2$ pairs, discarding the two
excluded cases and any pair for which the four rows stacked
have determinant of absolute value greater than one. Compute
the two minor vectors and sort $A,B$. The counts by $|z|$ are
\[
\begin{array}{c|rrrrr}
 (A,B)\backslash |z|&0&1&2&3&4\\
 \hline
 (4,4)&24&0&0&0&0\\
 (4,5)&32&192&0&96&0\\
 (5,5)&64&32&192&0&128 .
\end{array}
\]
For example the vectors in this test are
$(1,c,d,-a,-b,ad-bc)$ and $(h,g,1,fg-eh,f,e)$.
The indicated tests are necessary. We do not assert that all
$760$ remaining pairs are attainable. Lean checks the number of survivors and
the bounds on the inner products by finite reduction.

\subsection{The spectral inequality}
Let the eigenvalues of $S$ be $0<a\le b\le c\le d$, reusing
letters from the finite check. Rotate to an orthonormal eigenbasis
and keep the notation $l,r$ for the new minor vectors. Their
Gram matrix is unchanged, by the Cauchy--Binet formula. The
same formula applied to the two covariance determinants gives
\[
      \sum_j m_j(l_j^2+r_j^2)\le2 ,
\]
where the six $m_j$ are the pair products of the eigenvalues.
The smallest is $ab$, at the pair indexed by $1$, and all others
are at least $ac$.

For the three rows of the preceding table take $(U,V)$ equal to
$(800,800)$, $(1509,291)$ and $(1800,200)$ respectively.
Then $U+V=200(A+B)$ and
\[
                  l_1^2+r_1^2\le U/200 .
\]
Indeed the Gram matrix with entries $A,z,z,B$ is bounded above
by $(U/200)I$. The two diagonal inequalities and
$(200z)^2\le(U-200A)(U-200B)$ follow from the table.
The squared norm of any row of the matrix with columns $l,r$
is at most its largest squared singular value. With $w=Ub+Vc$
we conclude
\[
     2\ge ac(A+B)-a(c-b)(l_1^2+r_1^2)\ge aw/200.
\]
Set $s=b+c$. Thus $aw\le400$ and $w\ge200s$. From
$a+s+d\le4$ we have $sd\le4-sa$, using $s(4-s)\le4$.
Writing $x=aw$ gives
\begin{equation}\label{eq:last}
          s(aw)(dw)\le x(4w-sx)\le1600(w-100s).
\end{equation}
The second inequality follows by monotonicity on $[0,400]$.

We give the remaining scalar check explicitly. For all three
choices of $U,V$,
\begin{equation}\label{eq:cubic}
            7s w^2-25600bc(w-100s)\ge0
                   \qquad (0<b\le c).
\end{equation}
For $U=V=800$ the difference is $4480000s(c-b)^2$.
For the other two cases use homogeneity. The following substitutions
cover the cone $0\le b\le c$ with $u,v\ge0$. The entries in the
right column are the coefficients of $u^3,u^2v,uv^2,v^3$ in
\eqn{cubic}, in that order.
\[
\begin{array}{c|c|r}
 U&(b,c)&\text{coefficients}\\
 \hline
1509&(u+27v,u+53v)&(4400000,135316800,137601784,2092973760)\\
1509&(27u,53u+v)&(2092973760,98602812,144222444,592767)\\
1800&(u+v,u+3v)&(9920000,10880000,6400000,7680000)\\
1800&(u,3u+v)&(7680000,8320000,5280000,280000)
\end{array}
\]
Multiplying \eqn{last} by $16bc$ and applying \eqn{cubic} gives
$16abcd\,s w^2\le7s w^2$, which proves
Theorem~\ref{th:area}.

\section{Scope and verification}\label{sec:scope}

The conversions use a common additive exponent before taking
the sum of powers. It remains open whether one can obtain
comparably efficient restrictions when the local maps on the
different copies have no such relation. In particular,
Theorem~\ref{th:family} bounds only the specified procedures.
The all-length inverse-polynomial question for arbitrary rational
maps remains open.

\subsection*{Formal verification}
The accompanying Lean 4.37.1 project proves the finite selection,
interpolation and lifting results. The following names omit the
prefix \Lean{Audit.Scalar}.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Result & Declaration\\
\midrule
Zeros of signed sums & \Lean{zero\_count}, \Lean{parity\_chain}, \Lean{few}\\
Cyclic residues & \Lean{coded}\\
Common budget & \Lean{normal\_form}, \Lean{back\_at\_cost}\\
Deleting the filter & \Lean{unfilter}, \Lean{one\_copy}\\
Sharpness for arrays & \Lean{selected\_exact}, \Lean{coordinate\_limit}\\
Fixed linear maps & \Lean{augmented\_iff}, \Lean{full\_lift}\\
Coordinate orbits & \Lean{orbit\_iff}, \Lean{same\_width}, \Lean{same\_budget}\\
Larger width & \Lean{lifted}, \Lean{from\_orbit}\\
Tripartite estimate & \Lean{triangle\_cover}, \Lean{triangle\_price}\\
Summation over batches & \Lean{batch\_price}\\
Multiple contours & \Lean{many\_cycles}, \Lean{rewire}\\
Probability ratio & \Lean{Audit.Histogram.balanced}\\
Four-site arithmetic & \Lean{Audit.Volume.covariance\_bound}\\
\bottomrule
\end{tabular}
\end{center}

The scalar statements transport individual witnesses, written as
explicit arrays, addresses and sets of labels. The probability
comparison is Lemma~\ref{lem:prob}.

\subsection*{The sharp determinant bound}
The declarations below have prefix \Lean{Audit.Mix}. They
use actual matrices with real entries. The central matrix and
the two outer matrices have integer entries. The quadratic form
is specified by its symmetric bilinear form. It may have real
coefficients.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Result & Declaration\\
\midrule
Recovery and quadratic locality & \Lean{Sites}, \Lean{Energy}\\
Normalization and signs & \Lean{central\_full}, \Lean{normalize\_local}, \Lean{signs}\\
Six-minor inequality & \Lean{plucker}\\
Two planes and their determinant & \Lean{principal\_axes}, \Lean{rect\_det}, \Lean{sharp\_dual}\\
One column & \Lean{four\_sites}, \Lean{four\_limit}, \Lean{equality}\\
Correlation and optimal value & \Lean{correlated}, \Lean{obtainable}, \Lean{optimum}\\
\bottomrule
\end{tabular}
\end{center}

For Theorem~\ref{th:weighted}, the covariance is represented as
$YY^\top$, with a nonsingular upper block triangular factor $Y$.
This parametrizes all positive definite matrices, by Cholesky
factorization in reverse order. The formalization starts with
the factor as data. It proves the inequality with exponents
cleared and exhibits attainment for every column count. In the
two-plane argument Lean expands a four-by-four determinant and
checks the contraction directly. The proof in the paper uses
convexity for this step. For the separate calculation in
Section~\ref{sec:area}, Lean checks the restrictions on the minor
table and the last inequality from the eigenbasis hypotheses.

The equality classification, Gaussian extremality and integral
inequality, the graph removal estimate and tree grouping,
the volume and asymptotic arguments, and the combined test
bound in Section~\ref{sec:loss} are paper arguments. The
rational certificates for eight and sixteen sites are checked
by the separate integer script \Lean{areas.py}.

\subsection*{AI USE DECLARATION}
OpenAI Codex developed the proofs and applications, wrote the
article and the Lean project, and prepared the references and
verification scripts. The tree calculation uses the contributor's
earlier work and related working notes. The formal checks do not
establish literature priority or constitute independent review.

\end{document}